\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.85in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Seed entropy and critical scaling in exact causal channel simulation},
  pdfsubject={Information theory, exact simulation and minimum entropy coupling},
  pdfkeywords={Channel simulation, minimum entropy coupling, causal strategies, optimal stopping},
  pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true
}
\allowdisplaybreaks[1]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\frpart}[1]{\left\{#1\right\}}
\newcommand{\W}{W_0}
\DeclareMathOperator{\Var}{Var}
\numberwithin{equation}{section}
\title[Seed entropy in exact causal channel simulation]{Seed entropy and critical scaling in exact causal channel simulation}
\author{Kevin Cui}
\date{December 28, 2026}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering
  \Large\bfseries\parbox{.68\textwidth}{\centering\@title}\par\endgroup}
\makeatother
\begin{document}
\begin{abstract}
A simulator draws a single random seed before the first request to a
finite memoryless channel. Each response can depend on the seed and
the input prefix, and every input word must induce the exact product
law. We prove that the minimum seed entropy per use converges to the
largest row entropy. At every horizon, an integral of optimal information
tails over adaptive input choices determines the minimum to within
$\log_2 e$ bits. For a channel on a fixed alphabet of $s$ letters
with a uniform row, we study the excess above $n\log_2 s$ bits.
Let $v_n$ be the largest chi-squared divergence of a row from
uniformity. If $v_n\to0$ and $nv_n\to\tau$, the excess converges to
a universal function of $\tau$. We characterize this function by a
variational formula, give a finite approximation with an error bound,
and prove strict separation from the Gaussian crossing area at every
positive finite time. For a fixed pair of coins with head probabilities $1/2$ and $1/4$,
the excess converges exponentially to a constant between $1.0796$
and $1.2043$ bits.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Seed entropy in exact causal channel simulation}

\section{Introduction}\label{sec:intro}

Suppose that a caller may request a fair coin or a coin with head
probability $1/4$ at each of $n$ steps. The simulator must answer
immediately. It knows $n$ and draws all its randomness before hearing
the first request. A run of fair requests requires $n$ bits of entropy.
For one request, preparing for either coin costs $3/2$ bits. How much
of that extra half bit must be paid again at later steps?

Maniches~\cite[\S10]{Maniches} bounded the asymptotic cost per step
between $1$ and $1.2875313150\ldots$ bits. We show that the entire
excess stays bounded. More generally, the largest row entropy
determines the rate of every finite memoryless channel. The excess
retains information about the causal constraint that the rate alone
does not capture.

\subsection{Model and rate theorem}
Let $W$ be a memoryless channel with nonempty finite input and output
alphabets $\X$ and $\Y$. Write $W_x(y)=W(y\mid x)$. Fix a horizon
$n\ge 1$. A discrete seed $Z$ has the same prior law for every prescribed input word.
For each $1\le j\le n$, a deterministic function $f_j$ returns
$Y_j=f_j(Z,x^j)$, where $x^j=(x_1,\ldots,x_j)$. We require
\begin{equation}\label{eq:exact}
 \PP\bigl\{ f_j(Z,x^j)=y_j \text{ for }1\le j\le n\bigr\}
       =\prod_{j=1}^n W_{x_j}(y_j)
 \qquad(x^n\in\X^n,\ y^n\in\Y^n).
\end{equation}
Only $Z$ is random in~\eqref{eq:exact} \cite[Definition~1]{Maniches}. We write $\log$ for $\log_2$.

Let $C_n(W)$ be the minimum of $H(Z)$ in~\eqref{eq:exact}. The law of
$Z$ may be nonuniform and may depend on $n$ and $W$. Write
\[
 h=\max_{x\in\X} H(W_x),\qquad
 v=\max_{x\in\X}\Var_{Y\sim W_x}\bigl[-\log W_x(Y)\bigr].
\]
We omit zero entries when computing information.

\begin{mainthm}
For every finite memoryless channel and every $n\ge1$,
\begin{equation}\label{eq:main}
 nh\le C_n(W)\le nh+2\sqrt{nv}+\log e .
\end{equation}
In particular, $\lim_{n\to\infty}C_n(W)/n=h$.
If some row is uniform on $s$ symbols and every row has support of
size at most $s$, then $C_n(W)\le n\log s+\log e$.
\end{mainthm}

The proof uses two ways to traverse the same tree. A deterministic
response rule chooses outputs. An adaptive test chooses inputs. The two choices meet at one leaf. We construct a seed by repeatedly
assigning the largest feasible mass to a response rule. At each step,
a test certifies that no larger mass is feasible. Those same tests
control the total probability carried by small seed atoms.
This yields a finite-horizon guarantee
\[
 D_n\le C_n(W)\le D_n+\log e ,
\]
where $D_n$ integrates the largest attainable information tail at
each threshold. The maximizing policy may depend on the threshold.
Sections~\ref{sec:tree} and~\ref{sec:profile} prove the guarantee
and show that the order $\sqrt n$ in~\eqref{eq:main} is sharp.

\subsection{Critical scaling}
Consider a sequence of channels on $s\ge2$ output letters, each
containing the uniform row. The number of input rows may vary.
Write $E_n=C_n(W^{(n)})-n\log s$ in bits and set
\[
 v_n=\max_x\frac1s\sum_{i=1}^s(sW_x^{(n)}(i)-1)^2.
\]
Here $v_n$ measures divergence from uniformity. The variance $v$
in~\eqref{eq:main} measures fluctuations in information.
For $v_n\to0$ the following limits hold. Equation~\eqref{eq:curve} defines $\mathcal F$
in natural units.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Scale & Limiting excess in bits & Reference\\
\midrule
$nv_n\to0$ & $0$ & Theorem~\ref{th:transition}\\
$nv_n\to\tau\in(0,\infty)$ & $\mathcal F(\tau)/\ln 2$ & Theorem~\ref{th:curve}\\
$nv_n\to\infty$ & $\log e$ & Theorem~\ref{th:transition}\\
\bottomrule
\end{tabular}
\end{center}
The same $\mathcal F$ applies for every fixed $s$. For two coins of
parameters $1/2$ and $1/2-\epsilon_n$ the scale is $4n\epsilon_n^2$.
As $h_n=\sqrt{nv_n}$ tends to zero through positive values,
$E_n\sim\sqrt{2/\pi}\,h_n\log(1/h_n)$. At the two extreme scales
the ranked masses of every near-optimal seed approach, respectively,
a uniform list and a geometric list in total variation.

The obstacle at positive finite time is that all atom sizes must fit
simultaneously for each requested row. Section~\ref{sec:phase}
establishes the two extreme limits. Section~\ref{sec:curve} retains the
joint packing constraints through a family of convex sets and derives
a differential inequality for their support functions. A common
coordinate reduction controls the errors across all rows. Theorem~\ref{th:strict} shows that the resulting cost strictly exceeds the
Gaussian crossing area at every positive finite time.

\subsection{Fixed bias}
Listing the biased coin first gives
\begin{equation}\label{eq:W}
 \W=\begin{pmatrix}1/4&3/4\\[1pt]1/2&1/2\end{pmatrix},
 \qquad n\le C_n(\W)\le n+\log e .
\end{equation}
Thus the asymptotic rate in \cite[\S10]{Maniches} is exactly one bit.
We also study the \emph{total excess} $c_n=C_n(\W)-n$.

\begin{theorem}\label{th:excess}
The sequence $(c_n)$ is nondecreasing and converges to $c_*$, where
\begin{equation}\label{eq:constant}
 1.0796059301438< c_*<1.204220943369 .
\end{equation}
\end{theorem}

Section~\ref{sec:walk} proves convergence and gives an effective series
for $c_*$. Section~\ref{sec:multi} gives an exponential estimate when
several lower-entropy rows compete with the uniform row. At fixed bias
the individual jumps in the likelihood ratio remain large. Section~\ref{sec:integer} uses integer configurations to compute the limit
with a prescribed error. Appendix~\ref{sec:lower-app} obtains a
lower bound by comparing seed atoms at shared prefixes, and
Appendix~\ref{sec:dyadic} constructs upper bounds by packing response
rules. Appendix~\ref{sec:checks} gives the arithmetic for
\eqref{eq:constant}. Section~\ref{sec:questions} extends the rate argument to channels with a finite observable state.

\subsection{Choice of randomness model}
A seed value specifies a deterministic response at every input prefix.
Identifying values with identical responses can only reduce entropy.
There are finitely many such response trees. Their distributions
satisfying~\eqref{eq:exact} form a nonempty compact polytope, since
independent draws at the input prefixes give a realization. Hence
the minimum exists. Storage and computation are unrestricted. We charge
Shannon entropy. Two other requirements would change the problem.

A single discrete seed law cannot serve $\W$ for all horizons.
An atom of mass $p>0$ determines an output word on $n$ fair requests,
so $p\le 2^{-n}$ for every $n$, an impossibility. A fixed
budget of independent fair bits for $\W$ would cost exactly $2n$ bits.
On $n$ biased requests the all-zero event has probability $4^{-n}$,
which must be a multiple of $2^{-m}$ for a budget of $m$ bits.
Conversely, two fresh bits per request suffice for either row.

\subsection{Relation to channel simulation and coupling}
In the fixed-length approximation problem of Steinberg and
Verd\'u~\cite{SV}, the optimal randomness rate for arbitrary inputs is
also $h$. That model permits the sampling function to use the complete
input word and requires the worst-case total variation error to tend to
zero \cite[Definition 66 and Theorem 67]{LiBook}. Here a single draw
must support all prefixes, and the error in~\eqref{eq:exact} is zero
at every length.

At one use, $C_1(W)$ is the minimum joint entropy among couplings of
the rows of $W$. Li~\cite{LiCoupling} and Compton et
al.~\cite{Compton} give approximation guarantees for this problem.
Shkel and Yadav~\cite{SY} give an information spectrum converse.
For a fixed number of marginals, Compton~\cite{ComptonPTAS} gives
a polynomial-time approximation scheme. With several requests, even
a coupling of all complete output laws may assign different answers
to the same input prefix. The representation by pure strategies in
games with perfect recall~\cite[\S4]{KM} enforces this consistency.

A comparison with the coupling of just two product laws illustrates
the role of the input family. For the two constant input words of
$\W$, Corollary~6 of Yu and Tan~\cite{YuTan} implies that the minimum
joint entropy exceeds $n$ by a quantity tending to zero exponentially,
since the two row entropies differ. A causal simulator must also serve
every mixed request sequence, consistently on common prefixes.
Its excess stays bounded away from zero by~\eqref{eq:constant}.
This comparison changes both the input family and the consistency
requirement. It does not isolate the cost of either constraint alone.

\section{Response trees and the support bound}\label{sec:tree}

\subsection{Two ways to traverse the tree}
Expand a history into a rooted tree of depth $2n$. First the caller
chooses an input $x$. Then the simulator returns an output $y$.
These two types of nodes alternate. Give the root mass $1$. At an input
node copy its mass to \emph{each} child. At an output node split the
mass according to the row just requested. Denote the resulting masses
by $q_u$. In particular a leaf $\ell=(x^n,y^n)$ has mass equal to
the right side of~\eqref{eq:exact}. These masses specify probabilities
for fixed requests. Summing them over all input words would count the
same randomness many times.

A \emph{plan} keeps all inputs and chooses one output at each retained
output node. Its past outputs are determined by the plan and the input
prefix, as required in~\eqref{eq:exact}. A \emph{test} $\sigma$ keeps
all outputs and chooses one input at each retained input node. It can
base that choice on the history. Denote its leaves by $L_\sigma$.
A plan and a test meet at exactly one leaf.

For every test, $\sum_{\ell\in L_\sigma}q_\ell=1$. Fix a retained
leaf. The seeds reaching it under the test are exactly those producing
its output word when we prescribe its input word in advance. Indeed,
agreement on past outputs forces the test to choose the prescribed next
input. Induction and~\eqref{eq:exact} thus give probability $q_\ell$
to this path. This is a joint event, with no conditioning on the
realized input word. Under feedback the inputs can depend on $Z$.
For instance, with $\W$ and $X_1=1$, taking $X_2=Y_1$ makes $X_2$
a fair bit determined by $Z$.

\subsection{Removing a plan of maximum weight}
Start with $r=q$. A residual table is nonnegative with root mass
$M\le1$. At input nodes $r_{ux}=r_u$ for each $x$, and at output
nodes $r_u=\sum_y r_{uy}$. The output proportions may change.
Compute a capacity from the leaves upward by
\begin{equation}\label{eq:cap}
 d_u=
 \begin{cases}
 r_u,&u\text{ a leaf},\\
 \min_x d_{ux},&u\text{ an input node},\\
 \max_y d_{uy},&u\text{ an output node}.
 \end{cases}
\end{equation}
Here $ux$ and $uy$ denote children. Induction gives $0\le d_u\le r_u$,
with $d_u>0$ whenever $r_u>0$.

\begin{lemma}\label{lem:peel}
Suppose $M>0$ and let $g$ be the root capacity. There is a plan whose
retained nodes all have residual mass at least $g$. There is also a
test whose retained leaves all have residual mass at most $g$.
\end{lemma}

\begin{proof}
For the plan choose a maximizing output whenever an output is due.
Capacities are nondecreasing along each retained path.
For the test choose a minimizing input whenever an input is due.
Capacities are nonincreasing along each of its paths.
At a leaf the capacity equals the residual mass.
\end{proof}

Subtract $g$ from the mass of every node of the plan in
Lemma~\ref{lem:peel}. At each visited input node all children lose
$g$, and at each visited output node just one child loses $g$. The
residual rules are preserved. At the unique leaf where the plan meets
the test, exactly $g$ remains before subtraction. Thus at least one
positive leaf disappears at each step. The test also certifies that
no larger weight could have been removed in one plan.

The procedure terminates after at most the initial number of positive
leaves. The removed weights $g_1,\ldots,g_m$ sum to one and are
nonincreasing by monotonicity of~\eqref{eq:cap}. Let $G$ select the
$i$th plan with probability $g_i$. Every leaf has been exhausted
exactly, so drawing $G$ once gives~\eqref{eq:exact}. All subtractions
take place before the first request.

\begin{example}\label{ex:one}
For a single request to $\W$, the two rows have maximum entries
$3/4$ and $1/2$. The first plan therefore has weight $1/2$.
With ties resolved in favor of output $0$, the construction gives
\[
\begin{array}{c|ccc}
  \text{Seed value} & 1&2&3\\ \hline
  \text{Probability} & 1/2&1/4&1/4\\
  \text{Output for input }0 & 1&0&1\\
  \text{Output for input }1 & 0&1&1
\end{array}
\]
The two rows give the required laws with a common seed of entropy
$3/2$ bits, the optimum in \cite[Proposition~3]{Maniches}.
To see this, let $u$ be the probability that both
outputs would be zero. The four joint masses are
$u,1/4-u,1/2-u,1/4+u$ for $0\le u\le1/4$. Entropy is concave in $u$
and has value $3/2$ at both endpoints.
\end{example}

\subsection{A tail estimate for the seed}
For a discrete random variable $A$, set $I_A=-\log p_A(A)$ where
$p_A$ is its probability mass function. Thus $\E I_A=H(A)$.

\begin{lemma}\label{lem:tail}
For every $0<u\le1$, the distribution just constructed satisfies
\begin{equation}\label{eq:tail}
 \PP\{p_G(G)\le u\}
 \le \max_\sigma\sum_{\ell\in L_\sigma}\min(q_\ell,u).
\end{equation}
\end{lemma}

\begin{proof}
Just before the first removal of weight at most $u$, the root mass
equals the entire left side, by the ordering of the weights. Choose
the test in Lemma~\ref{lem:peel} for this residual table. Its leaf
masses sum to the root mass and each is bounded by both its original
mass and $u$. If there is no such removal the left side vanishes.
\end{proof}

\begin{proof}[Proof of the support bound and of \eqref{eq:W}]
If every row has at most $s$ positive entries, every test retains at
most $s^n$ positive leaves. Apply~\eqref{eq:tail} with $u=2^{-t}$ to get
\[
 H(G)=\int_0^\infty\PP\{I_G\ge t\}\,dt
 \le\int_0^\infty\min(1,s^n2^{-t})\,dt=n\log s+\log e .
\]
Repeating a uniform row on $s$ symbols forces output entropy $n\log s$.
The output is a function of the seed for that fixed input, which proves
the lower bound. For $\W$ take $s=2$.
\end{proof}

\section{An information profile for adaptive tests}\label{sec:profile}

A count of the leaves can lose information when no row is uniform on
the largest support. We now use their masses. Under a test $\sigma$,
let $I_\sigma$ take value $-\log q_\ell$ with probability $q_\ell$ at
each positive leaf of $L_\sigma$. For $t\ge0$ define
\begin{equation}\label{eq:profile}
 F_n(t)=\max_\sigma\PP_\sigma\{I_\sigma\ge t\},\qquad
 D_n=\int_0^\infty F_n(t)\,dt.
\end{equation}
The channel is fixed throughout. There are finitely many tests and
positive leaves, so $F_n$ is a step function with bounded support.
The test maximizing the tail may depend on $t$. This freedom will also
be important in Section~\ref{sec:walk}.

The order matters even for $n=1$. On an alphabet of 65 symbols, let
one row be uniform on 16 symbols and the other put mass $1/2$ on one
symbol and $1/128$ on each of the other 64. Both entropies are four
bits. Yet $F_1$ is one on $[0,4]$, one half on $(4,7]$ and zero
thereafter. Thus $D_1=11/2>4+\log e$. Replacing $D_n$ by the largest
mean information of any one test would invalidate the upper bound.

Every response tree specifies a leaf for each test. A random tree
therefore couples all the test leaf laws. The bound $D_n\le C_n(W)$
is the Shannon case of the information spectrum bound of Shkel and
Yadav~\cite[Corollary~1, (20)--(21)]{SY} applied to this family.
Strict and weak tails differ at only finitely many thresholds here.
See also the profile bound of Compton et al.~\cite[Theorem~3.4]{Compton}.
An arbitrary coupling can assign conflicting responses to a shared
prefix. The upper bound below enforces consistency by construction.

\begin{theorem}\label{th:profile}
For the seed $G$ constructed in Section~\ref{sec:tree},
\begin{equation}\label{eq:profilebound}
 D_n\le C_n(W)\le H(G)\le D_n+\log e .
\end{equation}
\end{theorem}

\begin{proof}
Under a fixed test, every seed value $z$ of positive probability leads
to a leaf whose probability is at least $p_Z(z)$. Thus $I_Z\ge I_\sigma$
under this coupling. Taking the maximum of the tail probabilities at
each threshold and integrating proves the lower bound.

For the other direction, Lemma~\ref{lem:tail} gives
\[
 \PP\{I_G\ge t\}\le
 \max_\sigma \E_\sigma\min(1,2^{I_\sigma-t}).
\]
For $a,t\ge0$ we have the identity
\[
 \min(1,2^{a-t})
 =2^{-t}+(\ln 2)\int_0^t 2^{s-t}\ind_{\{a\ge s\}}\,ds .
\]
Insert $I_\sigma$ for $a$ and bound its tail at $s$ by $F_n(s)$.
The resulting bound holds for every $\sigma$. Integrating over $t$ and
interchanging the two nonnegative integrals gives
\[
 H(G)\le\log e+\int_0^\infty F_n(s)
 \underbrace{\left((\ln 2)\int_s^\infty 2^{s-t}\,dt\right)}_{=1}\,ds .
\]
This proves~\eqref{eq:profilebound}.
\end{proof}

\begin{proof}[Proof of the Main Theorem]
For the lower bound, request a row of entropy $h$ at every step.
The resulting output word has entropy $nh$.

Fix a test and let $\mathcal F_{j-1}$ record the outputs before
step $j$. The chosen input $x_j$ is measurable with respect to this
history. Put $A_j=-\log W_{x_j}(Y_j)$. The path probabilities proved
in Section~\ref{sec:tree} give
\[
 I_\sigma=\sum_{j=1}^n A_j,\quad
 \E[A_j\mid\mathcal F_{j-1}]=H(W_{x_j})\le h,\quad
 \Var(A_j\mid\mathcal F_{j-1})\le v .
\]
Let $N_n=\sum_{j=1}^n(A_j-\E[A_j\mid\mathcal F_{j-1}])$.
These martingale differences are orthogonal, so $\E N_n^2\le nv$.
Since $I_\sigma\le nh+N_n$ almost surely, for $a>0$ we have
\[
 F_n(nh+a)\le\min(1,nv/a^2).
\]
This estimate is uniform over tests. Its integral over $a>0$ is
$2\sqrt{nv}$, with zero integral when $v=0$.
Now use Theorem~\ref{th:profile} and divide by $n$.
\end{proof}

\subsection{When does a bounded excess suffice?}
The support bound has a useful extension. Suppose every row of
entropy $h$ has constant information on its support. For such a row
$\E 2^{\lambda(A_j-h)}=1$ when it is requested. For every other row
the derivative of this expectation at $\lambda=0$ is strictly negative.
Finiteness gives one $\lambda>0$ for which all row expectations are
at most one. Iterating conditional expectations yields
$F_n(nh+a)\le2^{-\lambda a}$ for $a>0$. Consequently
\[
 0\le C_n(W)-nh\le \frac{1}{\lambda\ln 2}+\log e .
\]

In general the order $\sqrt n$ in~\eqref{eq:main} is necessary.
Take two rows $(1/2,1/2,0)$ and $(p,(1-p)/2,(1-p)/2)$, choosing
$p\in(1/2,1)$ so that the second row has entropy one.
Such a $p$ exists by continuity, and the information in the second
row has variance $\nu^2>0$. The first row alone gives $F_n(t)=1$
for $0\le t\le n$. Above $n$, use the second row at every step.
Let $S_n$ denote the sum of its $n$ independent centered information
values and write $u_+=\max(u,0)$. Then
\[
 C_n(W)-n\ge D_n-n\ge\E[(S_n)_+]
       =\left(\frac{\nu}{\sqrt{2\pi}}+o(1)\right)\sqrt n .
\]
The last equality follows from the central limit theorem and uniform
integrability, since $\E(S_n/\sqrt n)^2=\nu^2$.

\section{Fixed bias and the limiting excess}\label{sec:walk}

For $\W$, monotonicity follows from the path bound of
Maniches~\cite[Proposition~12]{Maniches}. We give the argument.
Request the fair row first. Conditional
on either first output, the remaining seed uncertainty must suffice for
an exact realization of length $n-1$. Indeed, for every fixed suffix of
inputs, divide~\eqref{eq:exact} by the probability $1/2$ of the first
output. The conditional seed law is the same for all such suffixes
because the first output cannot depend on them. Since $Y_1$ is a
function of $Z$ when the first input is fixed,
\[
 H(Z)=1+H(Z\mid Y_1)\ge1+C_{n-1}(\W),
 \qquad c_0=C_0(\W)=0 .
\]
Taking the minimum shows $c_n\ge c_{n-1}$. Equation~\eqref{eq:W}
bounds $c_n$ by $\log e$, so $c_*=\lim_n c_n$ exists.

\subsection{A random walk representation}
Under the channel law the fair row contributes exactly
one bit of information. A request for the biased row contributes one
bit plus an increment $\xi$ with law
\begin{equation}\label{eq:increments}
 \PP\{\xi=1\}=\tfrac14,\qquad
 \PP\{\xi=1-\log 3\}=\tfrac34 .
\end{equation}
Let $S_0=0$ and $S_k=\xi_1+\cdots+\xi_k$ for independent copies of
$\xi$. Put $M_n=\max_{0\le k\le n} S_k$.

\begin{proposition}\label{prop:walk}
For $\W$, the lower bound in~\eqref{eq:profilebound} satisfies
\begin{equation}\label{eq:walk}
 D_n-n=\E M_n=\sum_{k=1}^n\frac{\E[(S_k)_+]}{k}.
\end{equation}
\end{proposition}

\begin{proof}
For $0\le t\le n$ the all-fair test gives $F_n(t)=1$. For $a>0$,
prepare independent sequences of outcomes for the biased requests
and for the fair requests. Whatever the test does, its excess at
time $n$ is some $S_k$ with $k\le n$. Thus the probability of excess
at least $a$ is at most $\PP(M_n\ge a)$. Equality holds by requesting
the biased row until the first crossing $S_k\ge a$, then requesting
only the fair row. This proves the first equality by integration.

The second equality is the expected-maximum identity of
Spitzer~\cite{Spitzer}. We include the short cyclic argument.
Reversing the first $k$ increments gives
\[
 \E(M_k-M_{k-1})
 =\E\left[\left(\min_{1\le j\le k} S_j\right)_{\!+}\right].
\]
Fix a word of $k$ increments with total $s$. The sum over its $k$
cyclic shifts of the positive parts of their minimum nonempty prefix
sums is $s_+$. We count each starting position, even for periodic words.
For $s\le0$, the last prefix suffices to see this.
For $s>0$, extend the partial sums by $S_{i+k}=S_i+s$ and put
$m_i=\min_{j\ge i}S_j$. The minimum after index $i$ is attained
among the next $k$ positions. Hence the summand starting just after
$i$ is $(m_{i+1}-S_i)_+=m_{i+1}-m_i$. Summing gives $m_k-m_0=s$.
Cyclic invariance in law now gives $\E(M_k-M_{k-1})=\E[(S_k)_+]/k$.
Summing over $k$ proves~\eqref{eq:walk}.
\end{proof}

In particular, for every integer $T\ge1$ we have $c_*\ge c_T\ge L_T$,
where the binomial expansion of~\eqref{eq:walk} gives
\begin{equation}\label{eq:lower}
 L_T=\sum_{k=1}^T\frac{1}{k4^k}
        \sum_{\substack{0\le j\le k\\3^j<2^k}}
        \binom{k}{j}3^j(k-j\log 3).
\end{equation}
The integer test $3^j<2^k$ decides exactly which terms contribute.

For an illustration of feedback, take $n=3$ and $t=4$. With zero,
one, two or three biased requests fixed in advance, the respective
tail probabilities are $0$, $16/64$, $4/64$ and $10/64$. The crossing
rule instead succeeds if the first biased outcome is rare or if a
common outcome is followed by two rare ones. This gives
$F_3(4)=1/4+(3/4)(1/4)^2=19/64$.

\subsection{An effective series for the limit}\label{sec:extension}

A finite optimum gives both a lower bound and a controlled upper
bound on $c_*$. The key is that one extra fair bit handles the
first fair request wherever it occurs.

\begin{theorem}\label{th:extension}
Let $q_h$ denote the probability of output word $h$ on $n$ biased
requests. With $\rho=(\sqrt{1/2}+\sqrt{3/2})/2$, for all $n\ge0$,
\begin{align}
 0\le c_{n+1}-c_n
 &\le \tfrac12\sum_{h\in\{0,1\}^n}\min(q_h,2^{-n})
 \le \tfrac12\rho^n,\label{eq:increment}\\
 0\le c_*-c_n &\le \frac{\rho^n}{2(1-\rho)}.\label{eq:modulus}
\end{align}
\end{theorem}

\begin{proof}
Take a finite optimal $n$-step seed $Z$ and an independent fair bit
$F$. Projecting any refinement back to $(Z,F)$ preserves this joint
law. Answer the first fair request with $F$ and pass the other
requests to the $n$-step simulator, in their original order.
Before seeing a fair request pass every biased request directly
to that simulator while it has a step left. On every word with a
fair request the resulting output law is exact by independence.

Only the all-biased word requires another rule at the last step.
Before any inputs arrive, partition the atoms of $(Z,F)$ by the
hypothetical $n$-step biased output $h$. In the half with $F=0$
choose a subset of total mass $q_h/4$, splitting at most one atom
by taking them in any fixed order up to that mass. On the all-biased
word return the rare outcome at the last step exactly for the chosen
pieces. Conditional on $h$ the probability is $1/4$. The two rules
use the same refined seed, and they agree up to the first fair request
or the final step. No step needs a future input.

Splitting an atom of mass $p$ in two adds at most $p$ bits.
In group $h$ such an atom has mass at most $q_h/2$ and at most
$2^{-n}/2$ by the all-fair test for $Z$. This proves the first upper
bound. The lower bound is monotonicity. Finally
$\min(q_h,2^{-n})\le\sqrt{q_h2^{-n}}$ and the sum of the square
roots factors as $\rho^n$. Summing the geometric tail gives
\eqref{eq:modulus}.
\end{proof}

Here is an exact series with coefficients specified by finite rational
operations and logarithms. For $n\ge1$ form the matrix with one column
per deterministic response tree and one row per $(x^n,y^n)$, whose
entries indicate agreement. For every linearly independent subset of
columns solve the equations with right side~\eqref{eq:exact}.
Retain the consistent nonnegative solutions, extending by zeros.
For each such vector $p$ use a common denominator $b_n$ of all
retained coordinates and form the positive rational
\[
 J(p)=\prod_{i:p_i>0} p_i^{-b_n p_i},\qquad J_n=\min_p J(p).
\]
Use $J_0=b_0=1$. All columns and right sides are rational.
A vertex has independent support columns, since a dependence allows
a small perturbation of both signs. Conversely independent support
makes a feasible vector a vertex. Concavity gives an entropy minimum
at a vertex. Hence $\log J_n/b_n=C_n(\W)$ and
\begin{equation}\label{eq:series}
 c_*=\sum_{n=0}^{\infty}
 \left(\frac{\log J_{n+1}}{b_{n+1}}-\frac{\log J_n}{b_n}-1\right).
\end{equation}
All terms are nonnegative. After $n$ terms the remainder satisfies
\eqref{eq:modulus}. This makes the representation effective, though
enumerating response trees rapidly becomes impractical. For instance
$\rho<0.966$ gives $c_*-c_{512}<3\cdot10^{-7}$ bits.
The walk sum $L_{512}$ is only a lower bound on $c_{512}$.
The numerical interval in Theorem~\ref{th:excess} uses no assumed
value of that finite optimum.

\section{Exponential convergence with several nonuniform rows}\label{sec:multi}

The one exceptional input word in Theorem~\ref{th:extension} becomes
an entire tree when several rows are nonuniform. Refining the seed
separately for every word could incur a factor exponential in the
number of steps. We give a construction whose cost bound is independent
of the number of input rows.

Assume $W$ contains a row uniform on $s\ge2$ symbols. Write
$E_n(W)=C_n(W)-n\log s$. Let $\mathcal U$ consist of all rows
uniform on $s$ symbols, possibly on different supports, and let $b$
be the largest row support size. Conditioning on the first use of
a row in $\mathcal U$, as in Section~\ref{sec:walk}, proves that
$E_n$ is nondecreasing. If all rows belong to $\mathcal U$,
independent uniform symbols suffice and $E_n=0$.

\begin{theorem}\label{th:multi}
Suppose the remaining rows are nonempty and each has entropy
strictly below $\log s$. Choose $0<\alpha<1$ such that
\begin{equation}\label{eq:contraction}
 \theta=\max_{x\notin\mathcal U}
 s^{-\alpha}\sum_y W_x(y)^{1-\alpha}<1 .
\end{equation}
For any $\delta>0$ put
\[
 d_n=\min\left(1,\delta+
  \frac{((b-1)/s)^\alpha\theta^n}{1-e^{-\alpha\delta}}\right).
\]
Then
\begin{equation}\label{eq:multi}
 0\le E_{n+1}-E_n\le \delta\log e+
 d_n\left((n+1)\log(b/s)+\log(e/d_n)\right).
\end{equation}
In particular the limit $E_\infty$ exists and
$E_\infty-E_n=O_{s,b,\alpha,\theta}((n+1)\theta^{n/2})$.
The rows outside $\mathcal U$ may have more than $s$ positive entries.
\end{theorem}

\begin{proof}
For each remaining row the expression in~\eqref{eq:contraction}
equals one at zero and has derivative $(H(W_x)-\log s)\ln 2<0$
there. Finiteness gives a common $\alpha$.

\smallskip\noindent
\emph{A family of plans with a partial last step.}
Start from a finite optimal $n$-step seed and an independent uniform
symbol on $s$ letters. Each resulting atom has mass at most
$P=s^{-(n+1)}$ by the all-uniform test. Use the symbol for the
first request in $\mathcal U$, with a fixed relabeling for its row.
Pass all other requests, in order, to the $n$-step simulator.
Only the final output on words avoiding $\mathcal U$ is unspecified.
The existing outputs are causal. Every complete input word containing
a uniform request has the correct output law, and on all other words
the first $n$ responses do.

Round each atom down to the largest $a_j=P e^{-j\delta}$ below
or equal to it, with $j\ge0$ integral. The lost mass is at most
$1-e^{-\delta}\le\delta$. There are finitely many occupied classes.
For one such class of weight $a=a_j$ and count $m$, record the
integer numbers of its partial plans passing through the tree.
At a last output node where the response is unspecified, let $l$ be
the count there. Set the leaf capacities for input $x$ at this node
to $\lfloor l W_x(y)\rfloor$. Elsewhere use the recorded leaf counts.
The deficit at this last node is at most $\min(l,b-1)$.

\smallskip\noindent
\emph{Repacking one weight at a time.}
These integer capacities need not themselves satisfy the residual
equalities. The induction of Lemma~\ref{lem:pack} still applies to
arbitrary integer leaf capacities. Add counts over outputs, take the
minimum over inputs and join the retained lists across input choices.
The number of complete plans obtained at the root is the minimum
total leaf capacity over tests. This step can change which equal-weight
labels are paired across different input branches.

Before the last rounding, each test counts exactly $m$ plans if
the unspecified last nodes are treated as terminal. For a fixed test
the deficit in mass is therefore at most
\[
 \sum_{h}\min(q_h,(b-1)a)
 \le ((b-1)a)^\alpha\sum_h q_h^{1-\alpha},
\]
where $h$ ranges over its length-$n$ histories avoiding $\mathcal U$
whose last request also avoids $\mathcal U$. Here $q_h$ is the
original path probability, and $la\le q_h$. At every nonuniform
request, the sum of the $(1-\alpha)$ powers of the child masses
is at most $s^\alpha\theta$ times the corresponding power at the
parent. Branches encountering $\mathcal U$ leave this sum. Hence
$\sum_h q_h^{1-\alpha}\le(s^\alpha\theta)^n$ for every test.
The minimizing test may differ by class. The lost mass for this
class is at most $((b-1)/s)^\alpha e^{-j\alpha\delta}\theta^n$.
Summing the geometric series and the initial rounding loss gives
a total deficit $r\le d_n$.

Across classes the retained plans fit the original table. At a
specified leaf this follows from rounding down. At an unspecified
leaf it follows by summing $a\lfloor lW_x(y)\rfloor\le alW_x(y)$
over the classes. Nonnegative leaf remainders and the copying and
summing equalities give a valid residual table throughout.

\smallskip\noindent
\emph{Paying for the remainder.}
Measure excess relative to $(n+1)\log s$, so the contribution of an
atom $p$ is $p\log(P/p)$. It is nonnegative for every original
atom. Replacing $p$ by $a\le p$ with $p/a\le e^\delta$ increases
this contribution by at most $p\delta\log e$. Retaining fewer
atoms per class can only lower the rounded sum. Complete the
residual of mass $r$ by Lemma~\ref{lem:peel}. Applied to the
normalized residual, the support argument of Section~\ref{sec:tree}
bounds its entropy by $(n+1)\log b+\log e$. The additional excess is
thus at most $r((n+1)\log(b/s)+\log(e/r))$, interpreted as zero
at $r=0$. This is nondecreasing on $[0,1]$. This proves~\eqref{eq:multi}.
Taking $\delta=\theta^{n/2}$ gives $d_n=O(\theta^{n/2})$, since
$1-e^{-u}\ge u/2$ for $0\le u\le1$. Summing the resulting increment
bounds proves the remainder estimate.
\end{proof}

\begin{proposition}\label{prop:classification}
For a finite channel containing a uniform row on $s$ symbols,
the excess $E_n$ has the following three possibilities.
\begin{enumerate}
\item If $h>\log s$, then $E_n=n(h-\log s)+O_W(\sqrt n)$.
\item If $h=\log s$ and a maximizing row has nonconstant information,
then $E_n=\Theta_W(\sqrt n)$.
\item Otherwise $E_n$ has a finite limit with the exponential estimate
above, or vanishes identically. The limit is zero exactly when every
entry of $W$ is a multiple of $1/s$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first case follows from the Main Theorem. In the second, use the
uniform row up to the threshold $n\log s$ in the profile integral and
the positive-variance maximizing row above it. The positive-part
argument in Section~\ref{sec:profile} gives the lower order
$\sqrt n$, and the Main Theorem supplies the upper order.
In the last case all maximizing rows are uniform on $s$ symbols.
Theorem~\ref{th:multi} applies when there are other rows.
For a zero limit, monotonicity forces $C_1=\log s$. A one-use
optimal seed is then determined by its uniform output, by the
entropy chain rule. Thus it has $s$ equal masses and every row is
an image of this law. Conversely such images can be sampled using
one fresh uniform symbol per step.
\end{proof}

\section{Universal seeds and the transition near uniformity}\label{sec:phase}

For the rest of this section $s\ge2$ is fixed, every row has at most
$s$ positive entries and $K=s^n$. We pad rows by zeros and relabel
their symbols to work on the same $s$ letters. We first allow the
table to vary while keeping one seed law. We then ask when a table
of just two rows already requires essentially that law.

\subsection{Which seeds work for every table?}

Say a probability list $p_1\ge p_2\ge\cdots$ is universal at
$(s,n)$ if the same list admits an exact causal realization for
every finite table in this class. The response functions may depend
on the table. Write $R_i=\sum_{j\ge i}p_j$.

\begin{theorem}\label{th:universal}
A list is universal at $(s,n)$ if and only if
\begin{equation}\label{eq:hazard}
 p_i\le R_i/K\qquad\text{for every }i.
\end{equation}
The unique entropy-minimizing universal list, up to relabeling, is
\[
 \gamma_{K,i}=K^{-1}(1-K^{-1})^{i-1},\qquad i\ge1.
\]
Its entropy is $\log K+(K-1)\log(K/(K-1))$. This is also
$\sup_W C_n(W)$ over the finite tables in the class, with no
fixed bound on their input alphabet sizes.
\end{theorem}

\begin{proof}
At residual mass $R_i$, the bounding test in Lemma~\ref{lem:peel}
has at most $K$ positive leaves. Its largest residual leaf is at
least $R_i/K$. Thus the root capacity is at least $R_i/K$, and we
can remove a plan of the prescribed weight $p_i$. The remaining
root mass tends to zero, so every leaf is exhausted in the limit.

For necessity the uniform row forces $p_i\le1/K$. For any
$0\le u< p_i$, construct a finite table admitting a test with one
leaf of probability $1-(K-1)u$ and all $K-1$ others of probability
$u$. Include a uniform row. While every previous output is zero, at
step $j$ request a row with probability
\[
 \frac{s^{n-j}u}{1-(K-s^{n-j+1})u}
\]
at each nonzero letter and assign the rest to zero. The denominator
is the mass of the all-zero prefix and is at least $s^{n-j+1}u$.
After leaving this path always request the uniform row. This gives
the stated leaf law by splitting each departing branch uniformly.
All of the first $i$ atoms must go to the distinguished leaf.
Thus $1-R_i+p_i\le1-(K-1)u$. Letting $u$ increase to $p_i$ proves
\eqref{eq:hazard}.

Write $h_2$ for binary entropy. Revealing successive indicators of
the first occupied index gives $H(p)=\sum_i R_i h_2(p_i/R_i)$
over $R_i>0$. The identity holds also for countable lists by
truncating to a single tail cell and passing to the limit.
Since $h_2(t)/t$ is strictly decreasing on $(0,1]$, each term is
at least $p_i K h_2(1/K)$. Equality forces every positive hazard
$p_i/R_i$ to equal $1/K$, giving the stated geometric law.

For the supremum, one universal law gives the upper bound. For a
positive integer $m$ divisible by $K$, combine the rows just used for
$u=0,1/m,\ldots,1/K$ in one finite table. For any positive $p_i$ of
an optimal seed, use the largest grid point strictly below it.
The same argument gives $p_i\le R_i/K+(K-1)/(Km)$. Indices with
$R_i\ge m^{-1/2}$ carry mass at least $1-m^{-1/2}$ and on them
$p_i/R_i\le 1/K+(K-1)/(K\sqrt m)$. The entropy identity and
monotonicity above yield the lower bound by taking $m\to\infty$.
\end{proof}

\subsection{A size distribution and a ranked probability list}

Now require that the table contain the uniform row. For any exact
seed with ranked law $p$, put $S=Kp_Z(Z)$, so $0<S\le1$ almost
surely. Write $F(t)=\PP(S\le t)$ and
$N_p(t)=K^{-1}\#\{i: Kp_i>t\}$. In this section let
$\mathcal E(p)=(H(p)-\log K)\ln 2$ denote excess in natural units.
The identities
\begin{equation}\label{eq:size}
 \mathcal E(p)=\int_0^1 F(t)\frac{dt}{t},\qquad
 N_p(t)=\int_{(t,1]}\frac{dF(x)}x
\end{equation}
follow from the law of $S$. For the greedy seed of
Section~\ref{sec:tree}, Lemma~\ref{lem:tail} gives $F(t)\le t$.

\begin{lemma}\label{lem:rank}
For $A(p)=\int_0^1|F(t)-t|\,dt/t$,
\begin{align}
 \int_0^1|N_p(t)+\ln t|\,dt &\le 2A(p),\label{eq:rank}\\
 \|p-\gamma_K\|_{\rm TV}
 &\le A(p)+1-(K-1)\ln(K/(K-1)).\label{eq:ranktv}
\end{align}
Here total variation compares lists sorted by decreasing mass,
padding finite lists with zeros.
\end{lemma}

\begin{proof}
Subtract the second identity in~\eqref{eq:size} for the uniform
distribution on $(0,1)$, whose integral is $-\ln t$. Integration
by parts bounds the absolute difference by
$|F(t)-t|/t+\int_t^1 |F(x)-x|\,dx/x^2$. Integrating proves
\eqref{eq:rank}. For two sorted laws the superlevel sets are
initial segments, so their $\ell^1$ distance is the integral of the
absolute difference of their $N$ functions. For $\gamma_K$ the
size distribution satisfies $F(t)\le t$ by the geometric tail
formula, whence $A(\gamma_K)=1-\mathcal E(\gamma_K)$.
The triangle inequality and~\eqref{eq:rank} give~\eqref{eq:ranktv}.
\end{proof}

\subsection{What one additional row forces}\label{sec:one-row}

Fix a full-support row $q$ and put
$r=s\min_i q_i$ and $\zeta=\sum_i\sqrt{q_i/s}$.
Under uniform counting of successive outputs let
$U_j=\prod_{l=1}^j s q_{Y_l}$ with $U_0=1$.
This is the likelihood ratio of repeated requests for $q$ relative
to uniform outputs.

\begin{proposition}\label{prop:near}
For every feasible seed and $0<t<1$,
\begin{equation}\label{eq:near}
 F(t)\ge r(t-\zeta^n\sqrt t)_+,\qquad
 \mathcal E(p)\ge r(1-\zeta^n)^2 .
\end{equation}
If also $H(p)\le C_n(W)+\varepsilon$ in bits, then
\begin{equation}\label{eq:near-tv}
 A(p)\le 2\big[1-r(1-\zeta^n)^2\big]+\varepsilon\ln 2 .
\end{equation}
\end{proposition}

\begin{proof}
Request $q$ until $U_j\le t$ for the first time, then use uniform
requests. At a crossing the normalized probability of the final test
leaf is between $rt$ and $t$, and the seed atom lies inside it.
The probability of crossing under the channel is thus at least
$rt$ times the probability of crossing under uniform counting.
Under the latter measure, absence of a crossing implies $U_n>t$
for the uninterrupted product, whose square root has expectation
$\zeta^n$. Markov's inequality proves the tail estimate.
Integration from $\zeta^{2n}$ to one proves the entropy bound.
The integral of $(t-F(t))_+/t$ is at most $1-r(1-\zeta^n)^2$.
Use $A(p)=\mathcal E(p)-1+2\int_0^1(t-F(t))_+\,dt/t$
and the support bound to conclude.
\end{proof}

\subsection{The transition scale}

Consider finite tables $W^{(n)}$ on $s$ output letters, each with
a uniform row. Write
\[
 v_n=\max_x \frac1s\sum_{i=1}^s(s W^{(n)}_x(i)-1)^2,\qquad
 e_n=E_n(W^{(n)})\ln 2 .
\]
Thus $v_n$ is the largest chi-squared divergence of a row from
uniformity. The number of input rows may vary with $n$.

\begin{theorem}\label{th:transition}
Suppose $v_n\to0$. Then
\begin{align}
 e_n\to0 &\quad\Longleftrightarrow\quad nv_n\to0,\label{eq:flat}\\
 e_n\to1 &\quad\Longleftrightarrow\quad nv_n\to\infty.\label{eq:geom}
\end{align}
For any sequence of exact seeds of entropy $C_n(W^{(n)})+o(1)$
their ranked laws converge in total variation to the uniform list
on $K=s^n$ points in~\eqref{eq:flat}, and to $\gamma_K$
in~\eqref{eq:geom}. In the latter case $Kp_Z(Z)$ converges in law
to the uniform distribution on $(0,1)$. If $nv_n$ stays in a
compact subinterval of $(0,\infty)$, then
$0<\liminf e_n\le\limsup e_n<1$.
\end{theorem}

\begin{proof}
\emph{Lower estimate.}
Use a row $q$ attaining $v_n$ in Proposition~\ref{prop:near}.
Eventually it has full support and $r\to1$. Since
\[
 1-\zeta=\frac1{2s}\sum_i
 \frac{(s q_i-1)^2}{(\sqrt{s q_i}+1)^2},
\]
we have $1-\zeta\ge v_n/12$ for all sufficiently large $n$.
This excludes convergence to zero on any subsequence with $nv_n$
bounded away from zero. If $nv_n\to\infty$, then $\zeta^n\to0$
and the support bound gives $e_n\to1$. Equations~\eqref{eq:near-tv}
and~\eqref{eq:ranktv} prove the ranked assertion. The same bound
on $A(p)$ gives convergence of the size distribution to uniformity
by monotonicity of its distribution function.

\smallskip\noindent
\emph{The small-deviation regime.}
Under uniform counting in an arbitrary test let $U_j$ be the
product of the successive factors $sW^{(n)}_{x_l}(Y_l)$. Its
conditional mean multiplier is one and the conditional second
moment of the multiplier is at most $1+v_n$. Hence
$\E_{\rm u}(U_n-1)^2\le(1+v_n)^n-1=:V_n$.
If $nv_n\to0$ then $V_n\to0$. Take $a=1-V_n^{1/3}$ when
$0<V_n<1$. By Lemma~\ref{lem:pack}, plans of equal weight $a/K$
can cover mass
\[
 a\min_\sigma\E_{\rm u}\lfloor U_n/a\rfloor
 \ge a\min_\sigma\PP_{\rm u}(U_n\ge a)\ge a(1-V_n^{1/3}).
\]
The residual mass $m$ tends to zero. Completing greedily costs
at most $-(1-m)\ln a+m(1-\ln m)$ in excess natural units.
If $V_n=0$ use the uniform seed directly. This proves the
sufficiency in~\eqref{eq:flat}. For a ranked list with $p_i\le1/K$,
its total variation distance from the uniform list equals
$1-\sum_{i\le K}p_i$. This is at most $1-K\sum_i p_i^2$,
since assigning weights at most one of total $K$ to a decreasing
list gives a largest sum on its first $K$ entries. Use the weights
$Kp_i$. Finally $1-K\sum_i p_i^2=\E(1-S)\le\mathcal E(p)$.

\smallskip\noindent
\emph{A strict gap at bounded $nv_n$.}
Fix a subsequence with $nv_n\le L<\infty$. We show that even
the greedy seed has excess uniformly below one in natural units.
Write $a=1-\eta$, $0<\eta<1/4$, and $b=5/4$.
For every adaptive test, uniformly along this subsequence,
\begin{equation}\label{eq:band}
 \PP_{\rm u}(a\le U_n\le b)\ge 4\eta e^{-2BL}-o(1),
 \qquad B=b^2(4\pi)^2/2 .
\end{equation}
To see this, use $\phi(x)=\sin(\pi(x-a)/(b-a))$ on $[a,b]$
and zero outside. Inside the band the next displacement $D$ has
conditional mean zero, second moment at most $b^2v_n$ and
$|D|\le b\sqrt{s v_n}$. Eventually a single step from the band
cannot go farther than $b-a$ beyond either endpoint. There the
untruncated sine is nonpositive. Taylor expansion of that sine
through second order therefore gives
\[
 \E_{\rm u}[\phi(U_{j+1})\mid\mathcal F_j]
 \ge (1-Bv_n)\phi(U_j)-C_s v_n^{3/2}
\]
for a constant depending only on $s$, since $1/(b-a)\le4$.
Outside the band nonnegativity suffices. Iterate, using
$nv_n^{3/2}\to0$, $(1-Bv_n)^n\ge e^{-2BL}$ eventually and
$\phi(1)\ge 2\eta/(b-a)\ge4\eta$. This proves~\eqref{eq:band}.

Let $p$ now be the greedy list. Immediately after removing all
weights strictly larger than $a/K$, no further such weight fits.
Choose a bounding test with every residual leaf at most $a/K$.
At a leaf of normalized original mass $u$, each removal contributes
at most one in normalized units. Thus the count of earlier removals
there is at least $\lceil u-a\rceil$. Every removal meets the test
once, whence
\[
 N_p(a)\ge\E_{\rm u}\lceil U_n-a\rceil .
\]
The estimate~\eqref{eq:band} holds on the open band $(a,b)$ as
well, since $\phi$ vanishes at both endpoints. On that open band $\lceil u-a\rceil=1\ge u-a+1/2$. Elsewhere use
$\lceil u-a\rceil\ge u-a$. Thus
\[
 N_p(a)\ge \eta+2\eta e^{-2BL}-o(1).
\]
Choose a fixed $\eta$ small enough that
$-\ln(1-\eta)<\eta+\eta e^{-2BL}$. Then $N_p(a)$ exceeds
$-\ln a$ by a fixed positive amount for large $n$.
Since $N_p$ is nonincreasing, the gap persists on a fixed interval
just to the left of $a$. By~\eqref{eq:rank} this keeps $A(p)$
bounded away from zero. For the greedy seed $F(t)\le t$, so
$A(p)=1-\mathcal E(p)$. This proves $\limsup e_n<1$ on every
such subsequence and finishes the proof.
\end{proof}

\begin{example}\label{ex:near}
For one fair row and one row $(1/2-\epsilon,1/2+\epsilon)$,
$v_n=4\epsilon^2$. For large $n$, bias $n^{-3/4}$ gives vanishing excess,
whereas $n^{-1/4}$ gives limiting excess $\log e$ bits, although
both biases vanish. At $\epsilon=1/2048$ and $n=2^{28}$,
$r=1023/1024$ and
$\zeta^2=(1+\sqrt{1-2^{-20}})/2\le1-2^{-22}$.
Hence $\zeta^n\le e^{-32}<2^{-32}$. Equations~\eqref{eq:near}
and~\eqref{eq:near-tv} imply
\[
 1.44128 < E_n(W) < 1.44270\quad\text{bits},\qquad
 \|p-\gamma_K\|_{\rm TV}<0.001954
\]
for every entropy minimizer $p$, using~\eqref{eq:ranktv} and
$1-(K-1)\ln(K/(K-1))\le1/K$. These are analytic inequalities
with finite arithmetic certificates. No tree of this size was built.
\end{example}

\subsection{The leading term when the excess vanishes}\label{sec:small}

The small-deviation implication of Theorem~\ref{th:transition}
admits a sharper form. A first-order estimate of the missing mass
is insufficient by itself. The uniform row forces each deficit to
be filled by additional atoms in the very same output group.

\begin{theorem}\label{th:small}
In the setting of Theorem~\ref{th:transition} suppose
$h_n=\sqrt{nv_n}>0$ and $h_n\to0$ as $n\to\infty$.
Then
\begin{equation}\label{eq:sharp-small}
 E_n(W^{(n)})\sim\sqrt{2/\pi}\,h_n\log(1/h_n).
\end{equation}
The greedy seed has the same leading excess.
\end{theorem}

\begin{proof}
Fix $n$ and abbreviate $h_n$ to $h$. For the uniform counting
process of a test define
\[
 A_n(t)=\sup_\sigma\PP_{\rm u}\{\min_{0\le j\le n} U_j\le t\},
 \qquad m_n=\int_0^1 A_n(t)\,dt .
\]
We first prove
\begin{equation}\label{eq:area}
 m_n/h\longrightarrow\sqrt{2/\pi}.
\end{equation}

\smallskip\noindent
\emph{A uniform crossing estimate.}
Write $D_l=sW_{x_l}^{(n)}(Y_l)-1$ and set
$X_j=-\sum_{l\le j}D_l/h$, $M_j=(1-U_j)/h$. Under uniform
counting the $D_l$ have conditional mean zero, conditional second
moment at most $v_n$ and magnitude at most $\sqrt{s v_n}$.
By orthogonality,
\[
 \E_{\rm u}(M_n-X_n)^2
 \le \frac1n\sum_{l=1}^n \E_{\rm u}(U_{l-1}-1)^2
 \le (1+v_n)^n-1=O(h^2).
\]
The difference is a martingale, so its maximum absolute value
converges to zero in probability uniformly over tests, by stopping
its square at a first crossing.

For $z>0$ the supremum of $\PP_{\rm u}(\max_j X_j\ge z)$
converges to $2\Phi(-z)$, where $\Phi$ is the standard normal
distribution function. Here is a direct comparison, including
the effect of adaptive choices. For $\eta>0$ and $c\ge z$ use
\[
 L(u,x)=2\Phi\big((x-c)/\sqrt{1+\eta-u}\big),\qquad 0\le u\le1 .
\]
We have $L_u+L_{xx}/2=0$ and $L_{xx}\ge0$ for $x<c$.
Stop at the first $X_j\ge z$, or at $n$ if no crossing occurs.
Before stopping, the conditional expected increment of $L(j/n,X_j)$
is at most $O_{s,\eta}(n^{-3/2})$. Indeed the linear spatial term
has mean zero, the quadratic term uses variance at most $1/n$,
and the step has magnitude at most $\sqrt{s/n}$. The required
derivatives are bounded for fixed $\eta$. If a variance-maximizing
row is used at every step, the absolute expected increment obeys
the same bound.

With $c=z$ the stopped value is at least one on crossing and
nonnegative otherwise. Summing and letting $n\to\infty$ then
$\eta\downarrow0$ gives the upper limit. For the maximizing row
take $c=z+\xi$, $\xi>0$. Eventually the overshoot is less than
$\xi$, so on crossing the stopped value is at most one.
Without a crossing its terminal value is at most
$2\Phi(-\xi/\sqrt\eta)$. This gives the lower limit by sending
$n\to\infty$, $\eta\downarrow0$ and then $\xi\downarrow0$.

The uniform martingale comparison and continuity in $z$ now give
$A_n(1-hz)\to2\Phi(-z)$. Extend the left side by zero for $hz>1$.
Stopping $M_j^2$ at the first crossing and using
$\E_{\rm u}M_n^2\le((1+v_n)^n-1)/h^2\le2$ eventually gives the
integrable bound $\min(1,2/z^2)$. Integration over $z>0$ proves
\eqref{eq:area}, since $\int_0^\infty 2\Phi(-z)\,dz=\sqrt{2/\pi}$.

\smallskip\noindent
\emph{A greedy upper bound.}
For the greedy seed $p$, a test just after the last removal above
$t/K$ has residual leaf masses at most $t/K$. Each leaf of
normalized original mass greater than $t$ has been visited at
least once. Thus $N_p(t)\ge1-A_n(t)$. The mass $R$ after the
first $K$ atoms satisfies
\[
 R=\int_0^1 (1-N_p(t))_+\,dt\le m_n.
\]
The first $K$ atoms contribute at most $R$ in excess natural
units since $-x\ln x\le1-x$ on $[0,1]$. The remaining greedy
part contributes at most $R(1-\ln R)$ by the residual support
bound. Hence $\mathcal E(p)\le m_n(2-\ln m_n)$.

\smallskip\noindent
\emph{The cost of filling a uniform output group.}
For any seed, run the test maximizing $A_n(t)$ until the first
crossing and switch to the uniform row thereafter. The argument
of Proposition~\ref{prop:near} gives $F(t)\ge r_n t A_n(t)$
with $r_n=\min_{x,i}sW_x^{(n)}(i)\to1$. Put
$a=h\ln(1/h)$. For all large $n$ this lies in $(0,1/2)$.
The integrable bound used in~\eqref{eq:area} gives
$\int_0^{1-a}A_n(t)\,dt\le2h^2/a=o(h)$. Consequently
\begin{equation}\label{eq:small-loss}
 \E\min(1-S,a)=\int_{1-a}^1 F(t)\,dt\ge (1-o(1))m_n .
\end{equation}

Partition the atoms by their all-uniform output. Each of the $K$
groups has mass $1/K$. In group $i$ let the largest conditional
mass be $1-d_i$ and the conditional entropy in natural units be $H_i$.
Then $H_i\ge-\ln(1-d_i)\ge d_i$ and
$H_i\ge\ln(1/a)\min(d_i,a)$. For the latter, first distinguish
the largest atom from the rest and use monotonicity of binary
entropy up to $1/2$. When $d_i>1/2$, the first inequality gives
$H_i\ge\ln 2$. Within group $i$, the largest atom contributes at
most $\min(d_i,a)$ to the conditional mean in~\eqref{eq:small-loss}
and all others contribute at most $a d_i$ together. Averaging gives
\[
 \E\min(1-S,a)\le
 \big(1/\ln(1/a)+a\big)\mathcal E(p),
 \qquad \mathcal E(p)=K^{-1}\sum_i H_i .
\]
Since $\ln(1/a)\sim\ln(1/h)$, this matches the greedy upper bound
to first order. Converting natural units back to bits proves
\eqref{eq:sharp-small}.
\end{proof}

In particular, for a fair coin and a coin of bias $\epsilon_n$
with $0<\sqrt n\,|\epsilon_n|\to0$, the leading excess is
$\sqrt{8/\pi}\,\sqrt n\,|\epsilon_n|\log(1/(2\sqrt n\,|\epsilon_n|))$
bits. The coefficient does not depend on which sign the bias has.

\begin{proposition}\label{prop:halfnormal}
In Theorem~\ref{th:small} let $p$ be any sequence of feasible
seed laws whose excess divided by the optimal excess tends to one.
If $Z$ has this law and $G$ is a standard normal variable, then
\begin{equation}\label{eq:half}
 \frac{1-Kp_Z(Z)}{h_n}\ \Longrightarrow\ |G| .
\end{equation}
Moreover the smallest possible total variation distance between
a ranked feasible list and the uniform list on $K$ points is
asymptotic to $\sqrt{2/\pi}\,h_n$. Greedy removal achieves this
asymptotic minimum as well.
\end{proposition}

\begin{proof}
Put $h=h_n$, $a=h\ln(1/h)$ as above. For $0<z<a/h$,
\[
 F(1-hz)\ge r_n(1-hz) A_n(1-hz).
\]
Extend both functions of $z$ by zero outside this interval.
The right side converges in integral and pointwise on $(0,\infty)$
to $2\Phi(-z)$ by the dominating bound in the proof of
Theorem~\ref{th:small}. The integral of the left side is
$\E\min(1-S,a)/h$, which has upper limit $\sqrt{2/\pi}$ by the
uniform group inequality and the hypothesis on the excess.
Thus the difference tends to zero in $L^1$. Monotonicity of the
left side and continuity of the limit give convergence at each
$z>0$, proving~\eqref{eq:half}.

For the distance assertion take any feasible $p$. Since
$tN_p(t)\le1-F(t)$, its distance from the uniform list satisfies
\[
 \int_0^1(1-N_p(t))_+\,dt
 \ge \int_{1-a}^1\big(F(t)-(1-t)\big)\,dt
 \ge (1-o(1))m_n-a^2/2 .
\]
The last inequality uses~\eqref{eq:small-loss} for all feasible
laws. Since $a^2=o(h)$, the greedy upper bound $m_n$ matches.
\end{proof}

\subsection{Where the limiting cost is discontinuous}

\begin{theorem}\label{th:jump}
Fix $s\ge2$ output symbols and a finite number of labeled rows,
one of which is fixed to be uniform. On this space of tables,
$E_\infty(W)$ is continuous exactly at the tables having no other
uniform row. Every fixed table has $E_\infty(W)<\log e$ bits.
At any table with another uniform row, perturbing just that row
toward it through nonuniform rows gives limiting values tending to
$\log e$.
\end{theorem}

\begin{proof}
First consider a fixed table with at least one nonuniform row.
Let $d>0$ be the smallest total variation distance of a nonuniform
row from the uniform row. Under any test, $U_j$ is a martingale.
At the first nonuniform request the expected value of $(U_j-1)_+$
conditional on the preceding uniform history is at least $d$.
By convexity this expectation cannot decrease on continuation.
On paths never making such a request, $\lfloor U_n\rfloor=1$.
Partitioning by the first nonuniform request gives
$\E_{\rm u}\lfloor U_n\rfloor\ge d$, since
$\lfloor u\rfloor\ge(u-1)_+$.
Pack weights $1/K$ by Lemma~\ref{lem:pack} and complete greedily.
This gives
\begin{equation}\label{eq:fixed-gap}
 E_\infty(W)\le (1-d)\log(e/(1-d))<\log e .
\end{equation}
The all-uniform table has zero excess.

For a fixed horizon the cost is continuous. For the lower limit,
take a convergent subsequence of optimal distributions on the
finite set of response trees and use continuity of the prescribed
path probabilities and of entropy. For the upper limit, at any
fixed table all its positive leaf probabilities stay at least a
fraction $1-o(1)$ of their original values under perturbation.
Scale an optimal distribution by this common fraction. The
nonnegative residual table can be completed at vanishing extra cost
by Section~\ref{sec:tree}. This argument also covers zero entries.

If all other rows are nonuniform, the contraction in
Theorem~\ref{th:multi} can be chosen uniformly in a neighborhood
by continuity and finiteness. Consequently $E_n$ converges locally
uniformly and its limit is continuous. The case of just one fixed
row is immediate. If some other row is uniform, replace it by a
nearby nonuniform full-support row $q$. At each such table,
letting $n\to\infty$ in~\eqref{eq:near} gives
$E_\infty\ge s(\min_i q_i)\log e$, since $\zeta<1$.
This tends to $\log e$ as $q$ becomes uniform. The strict bound
at the original table proves discontinuity.
\end{proof}

In particular, for the two-row example above, writing $W_\epsilon$
for the table with bias $\epsilon$,
\[
 \lim_{\epsilon\downarrow0}\lim_{n\to\infty} E_n(W_\epsilon)=\log e,
 \qquad
 \lim_{n\to\infty}\lim_{\epsilon\downarrow0} E_n(W_\epsilon)=0 .
\]
Every finite horizon in both limits uses exact sampling.
The program \texttt{checks/transition.py} tests finite
instances of the class repacking, universal seed and stopping
arguments and verifies the numerical inequalities in
Example~\ref{ex:near}.

\section{The critical curve}\label{sec:curve}

We determine the entire transition by a variational formula. Its
data are packings into a single bin and a scalar differential
inequality for each supporting direction. The answer is independent
of the number of output letters, provided that number stays fixed.
A second formula uses only finite polytope operations and comes with
an error bound. Neither formula requires evaluating an optimal seed
entropy as an input.

\subsection{The formula}

Throughout this section excess entropy is in natural units. Write
\[
 \phi(r)=r(1-\ln r)\quad(0<r\le1),\qquad
 \phi(0)=0,\qquad \phi(r)=1\quad(r>1).
\]
This function is increasing in the weak sense, concave and
subadditive. Choose any finite list of sizes
$A=(a_1,\ldots,a_d)$ with $0<a_i\le1$. For $z\in\mathbb R$ set
\begin{align}
 B_A(z)&=\operatorname{conv}\left\{
 (a_i m_i)_{i=1}^d:\ m_i\in\mathbb Z_{\ge0},\
                  \sum_i a_i m_i\le e^z\right\},\label{eq:bin}\\
 J_A(x)&=\sum_i x_i\ln(1/a_i)+\phi\left(1-\sum_i x_i\right)
 \qquad (x\in B_A(0)).\label{eq:bin-price}
\end{align}
Each coordinate $x_i$ measures the mass of one type. At
the root a size $a_i$ represents an atom of probability $a_i/K$.
The last term in $J_A$ pays for a greedy completion.

All sets below are nonempty compact convex subsets of the
nonnegative orthant, closed under coordinatewise decreases within
that orthant. Write $h_C(p)=\max_{x\in C}p\cdot x$ for the support
function. It suffices to use $p\ge0$ with $\sum_i p_i=1$, since
a negative coordinate can be replaced by zero. A weighted sum of
sets denotes the set of the corresponding weighted sums of points.
Its support function is the weighted sum of support functions.

For a time horizon $\tau>0$ call a family $H(t,z)$ of such sets
admissible for $A$ if $H(t,z)\subseteq B_A(z)$ for
$0\le t\le\tau$, and the support functions $h(t,z,p)$ satisfy
\begin{equation}\label{eq:heat-set}
 \partial_t h\le0,\qquad
 \partial_t h\le\mathcal L h,\qquad
 \mathcal L h=\tfrac12(\partial_{zz}h-\partial_z h).
\end{equation}
Require the pure derivatives $h_t,h_{tt},h_z,h_{zz},h_{zzz}$
to be continuous and bounded in absolute value by $C e^z$ with
one finite $C$ for all the indicated directions. No mixed
derivative bound is required. Derivatives at time
endpoints are one-sided. We do not impose equality at time zero.
Define
\begin{equation}\label{eq:curve}
 \boxed{\displaystyle
 \mathcal F(\tau)=
 \inf_{A,H}\ \min_{x\in H(\tau,0)} J_A(x),\qquad
 \mathcal F(0)=0 .}
\end{equation}
The sets in a family must work for all directions simultaneously.
Optimizing a separate scalar stopping problem for each direction
can lose this constraint.

\begin{theorem}\label{th:curve}
Let $W^{(n)}$ be finite tables on a fixed number $s\ge2$ of
output letters, each containing the uniform row. For $v_n$ as in
Theorem~\ref{th:transition}, if $nv_n\to\tau\in[0,\infty)$, then
\begin{equation}\label{eq:curve-limit}
 C_n(W^{(n)})-n\log s\ \longrightarrow\
 \mathcal F(\tau)/\ln 2 .
\end{equation}
The function $\mathcal F$ is continuous, nondecreasing and
subadditive. For $0<\tau<\infty$ it lies strictly between zero and
one, and
\[
 \mathcal F(\tau)\sim\sqrt{2/\pi}\,\sqrt{\tau}\ln(1/\sqrt{\tau})
 \quad(\tau\downarrow0),\qquad
 \lim_{\tau\to\infty}\mathcal F(\tau)=1 .
\]
In particular a fair coin and a coin of bias
$\epsilon_n\sim b/\sqrt n$ have limiting excess
$\mathcal F(4b^2)/\ln 2$ bits for any fixed $b\ne0$.
\end{theorem}

\subsection{Finite convex recursion and integer implementation}

For a fixed table $W$ close to uniform, write
$D_{xy}=sW_x(y)-1$, $v_x=s^{-1}\sum_y D_{xy}^2$,
$v=\max_x v_x$ and $\mu=\sqrt{s v}$. Assume $\mu\le1/2$.
Let $P_x$ average a function of $z$ over translations by
$\ln(1+D_{xy})$ with weights $1/s$. Use the same convention for
sets, with weighted sums. Define
\begin{equation}\label{eq:poly}
 F^A_0(z)=B_A(z),\qquad
 F^A_{j+1}(z)=\bigcap_x P_x F^A_j(z),\qquad
 Z_A(n,W)=\min_{x\in F^A_n(0)}J_A(x).
\end{equation}
The uniform row makes these sets decreasing in $j$. They are
increasing in $z$. Each has total mass at most $e^z$.
At a node with $j$ steps remaining, $e^z$ is the path probability
times $s^{n-j}$. The coordinates describe masses normalized by
the same factor, or equivalently the sum of sizes divided by $s^j$.
Copying at an input and partitioning at an output thus give
exactly the intersection and averaging operations. In particular
any actual packing of atoms of these sizes belongs to the recursion.
The converse at a fixed horizon need not follow from convexity.

Write $e(n,W)=(C_n(W)-n\log s)\ln2$. For $L\ge3$ put
\[
 q=1-1/L,\qquad a=-\ln q,\qquad
 A_L=(1,q,\ldots,q^{L^2}),\qquad \eta_L=a+\phi(2/L).
\]

\begin{lemma}\label{lem:grid}
For the grid above, $Z_{A_L}(n,W)\le e(n,W)+\eta_L$.
For any finite list $A$ and any integer $0\le m\le n$,
\begin{equation}\label{eq:implement}
 e(n,W)\le Z_A(n,W)+\lambda+
 \phi\left(1-e^{-\lambda}+d(d+1)s^{-m}\right),
 \qquad \lambda=-m\ln(1-\mu).
\end{equation}
In particular the added cost in~\eqref{eq:implement} tends to
zero for fixed $d$ when $m\to\infty$ and $m\mu\to0$.
\end{lemma}

\begin{proof}
For a finite optimal seed the mass $r$ of the atoms with
$Kp_i\le u$ satisfies $r\le e u$, where $e$ here is the base of
natural logarithms. Indeed these atoms pay at least $r\ln(1/u)$
in excess. Removing them leaves a residual that can be completed
for at most $\phi(r)$ by the support estimate. Optimality gives
the claim. Discard sizes below $q^{L^2}$, of mass at most
$e^{1-L}\le 1/L$, and round each remaining size down to the grid.
The rounding loses at most $1/L$ further mass and increases the
retained contribution by at most $a$. The rounded collection is
an actual partial packing, proving the first assertion.

For the converse choose $x\in F^A_n(0)\subseteq F^A_{n-m}(0)$.
Using the latter membership, split the vector recursively for each
requested row over the first $n-m$ steps. At each resulting node
with state $z$ the vector belongs to $B_A(z)$. Express it as a
convex combination of at most $d+1$ integer configurations, by
eliminating affine dependencies among any larger number.
For each coefficient $w$ put its configuration into
$\lfloor s^m w\rfloor$ distinct bins among the $s^m$ suffix words.
Leave unused bins empty. Each bin now specifies a suffix output
word regardless of future requests. Reduce every size by the
common factor $e^{-\lambda}$. All complete leaf capacities are
respected because every suffix multiplier is at least $1-\mu$.

In the original size units, each coordinate has lost at most
$(d+1)e^z/s^m$ at that node. Propagate integer lists upwards,
separately for each type, by concatenating at outputs and truncating
to the shortest common length at inputs. Equal-type labels can be
matched arbitrarily across input choices. The normalized loss per
coordinate is bounded by $(d+1)e^z/s^m$ at every earlier node as
well, since $P_x e^z=e^z$. Thus at the root at most
$d(d+1)s^{-m}$ mass has been dropped before scaling.
The retained contribution increases by at most $\lambda$.
Complete the nonnegative residual greedily and use subadditivity
of $\phi$. Minimizing over $x$ proves~\eqref{eq:implement}.
\end{proof}

\begin{example}\label{ex:poly}
For $n=4$, $A=(7/8,1/2)$ and the two rows
$(1/2,1/2)$ and $(7/16,9/16)$, the maximal vertices of
$F^A_4(0)$ are $(0,19/32)$, $(7/16,1/4)$ and $(35/128,7/16)$.
Including the other vertices in the minimization gives
$1.309521892<Z_A(4,W)/\ln2<1.309521893$ bits.
This is a finite two-size objective. Its numerical value alone
does not estimate the limiting curve. The rational implementation
in \texttt{checks/packing.py} intersects the downward convex hulls
by imposing their supporting inequalities.
\end{example}

\subsection{Comparison with the differential inequalities}

We first record why the number of rows does not enter the error
bound. Suppose $h_C(p)\le h_B(p)+\xi$ for each normalized direction
and take $x\in C$. For any $p\ge0$ put $p'_i=p_i\ind_{\{x_i\ge\xi\}}$
and $y_i=(x_i-\xi)_+$. By homogeneity,
\[
 p\cdot y=p'\cdot x-\xi\sum_i p'_i
 \le h_B(p')\le h_B(p).
\]
This also holds if $p'=0$. Downward closure lets us restrict to
nonnegative separating directions, so $y\in B$. The same $y$ works
when the comparison holds for every member of a family of sets $B$.
We can therefore intersect over rows after applying this bound.

\begin{lemma}\label{lem:comparison}
Suppose a smooth family $H$ on $[0,nv]$ satisfies all the admissibility
conditions with derivative bound $C e^z$, except that the second
inequality of~\eqref{eq:heat-set} may read
$\partial_t h\le\mathcal L h+\kappa e^z$ for $\kappa\ge0$.
For $v>0$,
\begin{equation}\label{eq:trim}
 Z_A(n,W)\le\min_{x\in H(nv,0)}J_A(x)
       +\phi\big(dnv(\kappa+5C\mu)\big).
\end{equation}
\end{lemma}

\begin{proof}
Taylor expansion gives
\[
 |P_xh-h-v_x\mathcal L h|\le 4C e^z v_x\mu .
\]
Indeed the function $u\mapsto h(t,z+\ln(1+u),p)$ has third
derivative $(h_{zzz}-3h_{zz}+2h_z)/(1+u)^3$ evaluated at the
shifted point, bounded by $24 C e^z$ for $|u|\le1/2$. The linear
term averages to zero. Since $0\le v_x\le v$ and $h_t\le0$,
$v h_t\le v_x(\mathcal L h+\kappa e^z)$. A time expansion with
error at most $C e^z v^2/2$ gives
\[
 h(t+v,z,p)\le P_xh(t,z,p)+v(\kappa+5C\mu)e^z .
\]
By induction every point of $H(jv,z)$ fits $F^A_j(z)$ after a
coordinate trim of $jv(\kappa+5C\mu)e^z$. The base case follows
from the bin constraint. Write $\delta(z)=v(\kappa+5C\mu)e^z$.
For the induction step fix an input row. The one-step comparison
puts a point of $H((j+1)v,z)$, after trimming by $\delta(z)$, in
the average of the corresponding child sets $H(jv,\cdot)$.
Choose a decomposition into child points. Trimming each child by
its inductive allowance loses at most $jP_x\delta(z)=j\delta(z)$
per coordinate on average. Downward closure now puts the original
point trimmed by $(j+1)\delta(z)$ in the row average of the discrete
sets. This point works for every row, hence for their intersection.
At the root the linear part of $J_A$ can only decrease. The missing
mass increases by at most $dn\delta(0)$, so subadditivity of $\phi$
gives~\eqref{eq:trim}.
\end{proof}

\begin{lemma}\label{lem:smoothing}
Use a source table with largest variance $w>0$ and
$\nu=\sqrt{s_{\rm src}w}\le1/2$. Fix $0<a\le1$ and denote the
scaled list $e^{-a}A$ by $A'$. There is a family $H$ for $A'$
as in Lemma~\ref{lem:comparison} for all nonnegative times, with
\[
 C=(12/a)^3,\qquad \kappa=5C\nu,\qquad
 H(t,0)\supseteq e^{-a} F^A_N(0)\quad\text{if }Nw\ge t+a.
\]
The discrete sets on the right are for the source table.
\end{lemma}

\begin{proof}
Use $f(t,z,p)=h_{F^A_{\lfloor t/w\rfloor}(z)}(p)$.
It is measurable directly from
the locally finite step functions in the recursion. Let $k$ be the
density of a sum of six independent uniforms on $[0,a/6]$. Define
\begin{equation}\label{eq:smooth}
 h(t,z,p)=e^{-a}\iint k(r)k(y) f(t+r,z+y,p)\,dr\,dy .
\end{equation}
This is a support function, as follows by averaging support functions
of the finitely many sets met locally. The sets are downwards closed.
Since $e^{-a} B_A(z+a)=B_{A'}(z)$, the bin constraint holds.
Monotonicity proves the root inclusion and $h_t\le0$.
For $0\le j\le4$, the $L^1$ norm of the $j$th derivative of $k$
is at most $(12/a)^j$. Differentiate one uniform factor per
derivative, replacing it by the difference of two point masses
times $6/a$, and convolve the remaining factors. This gives the
required regularity and bounds because $f(t,z+y,p)\le e^{z+a}$.
In particular a derivative of orders $i,j$ in $t,z$ has bound
$(12/a)^{i+j}e^z$ for $i+j\le4$. This follows by moving both
derivatives onto the translated kernels. Their translates are
continuous in $L^1$, using a local extension by zero for negative
times. Thus $C$ suffices for the pure derivatives through order
three, and the fourth-order bounds can be used separately for
compactness.

For a source row attaining $w$, the discrete recursion gives
$f(t+w,z,p)\le P_x f(t,z,p)$. Translation commutes with smoothing.
Taylor expansion on the two sides as above gives
$h_t\le\mathcal L h+5C\nu e^z$.
\end{proof}

\subsection{Proof of the formula and an effective evaluation}

For a fixed table in this section the excess is nondecreasing in the horizon by
conditioning on an initial uniform request. It is subadditive by
using independent seeds for consecutive blocks. A useful continuous
modulus is
\[
 b(t)=\min\{1,2\sqrt{e^t-1}\},\qquad
 \omega(t)=\min\{1,b(t)+\phi(b(t))\}.
\]
For every horizon $j$, $e(j,W)\le\omega(jv)$. Indeed stopping
$(U_l-1)^2$ at the first crossing in the proof of
Theorem~\ref{th:small} bounds the crossing probability at level
$1-x$ by $\min(1,(e^{jv}-1)/x^2)$. Its integral over $0<x<1$
is at most $b(jv)$. Use the greedy upper bound there and the
support estimate. In particular changing a horizon by $j$ steps
changes the excess by at most $\omega(jv)$.

\begin{proof}[Proof of Theorem~\ref{th:curve}]
The case $\tau=0$ follows from the modulus. Assume $\tau>0$.
By the same modulus it suffices to take horizons
$N=\lfloor\tau/v\rfloor$ along any sequence of tables with $v\to0$
through positive values. Fix an admissible family on $[0,\tau]$.
By nesting $H(\tau,0)\subseteq H(Nv,0)$. Apply
Lemma~\ref{lem:comparison} with $\kappa=0$ and then
Lemma~\ref{lem:grid} with $m=\lfloor v^{-1/4}\rfloor$. The errors
vanish. Taking the infimum gives $\limsup e(N,W)\le\mathcal F(\tau)$.

For the reverse inequality take a subsequence approaching the
lower limit. Fix $L\ge3$, set $a=-\ln(1-1/L)$ and extend to
$N'=\lceil(\tau+a)/v\rceil$ steps. Choose $x$ minimizing
$J_{A_L}$ in the recursion at this extended horizon.
Lemma~\ref{lem:smoothing} puts $e^{-a}x$ in $H(\tau,0)$ for the
scaled list. It costs at most $J_{A_L}(x)+a+\phi(1-e^{-a})$,
by direct substitution in~\eqref{eq:bin-price}.

Pass to a further subsequence on which the points and the smoothed
support functions converge, including the derivatives used in
\eqref{eq:heat-set}. Here are details of the compactness step.
On compact rectangles the derivative bounds through order four
from~\eqref{eq:smooth} give equicontinuity in $t,z$. The same
bounds give uniform Lipschitz constants in $p$ for the derivatives,
by taking differences of support functions inside the integral
before differentiating the kernels. A diagonal subsequence over
compact rectangles and the compact direction simplex gives locally
uniform convergence. Integrating the convergent derivatives on
horizontal and vertical segments identifies them with the derivatives
of the limiting function, including one-sided time derivatives at the
endpoints. The limit is a support function in each
fiber, since the sets lie in a fixed compact box locally and the
support comparisons pass to the limit. Equivalently extend by
positive homogeneity and positive parts and use separation.
The limiting family satisfies the bin constraint and both differential
inequalities since $\nu\to0$. The limiting root point belongs to it.

Using Lemma~\ref{lem:grid} and the modulus now gives
\[
 \mathcal F(\tau)\le\liminf e(N,W)
        +\omega(a)+\eta_L+a+\phi(1-e^{-a}).
\]
Let $L\to\infty$. This proves the limit without selecting any
particular rate at which the rows approach uniformity.

Monotonicity, subadditivity and the modulus pass to the limit by
using the same two-row tables for any finite set of clock times,
rounding the horizons with an error of at most one step.
Theorem~\ref{th:transition} gives strict separation at positive
finite times. For any sequence of times tending to zero, choose
two-row tables with $nv=\tau$ exactly and $n$ so large that the
excess differs from $\mathcal F(\tau)$ by at most $\tau$ and
$n\to\infty$. Theorem~\ref{th:small} yields the stated equivalent.
For times tending to infinity choose $n$ large enough that $v\to0$
and the error tends to zero. Theorem~\ref{th:transition} then gives
the other endpoint.
\end{proof}

\begin{proposition}\label{prop:effective}
Take $L\ge3$, $a=-\ln(1-1/L)$, $C=(12/a)^3$ and
$\widetilde A_L=(1,q,\ldots,q^{L^2+1})$ with $d=L^2+2$.
For a table as in~\eqref{eq:poly} with $t=nv>a$ put
$Z=Z_{\widetilde A_L}(n,W)$. Then
\begin{equation}\label{eq:critical-error}
 |Z-\mathcal F(t)|\le
 \eta_L+\omega(a)+a+\phi(1-e^{-a})+\phi(5dCt\mu).
\end{equation}
\end{proposition}

\begin{proof}
Use the given finite table as source in Lemma~\ref{lem:smoothing}
with list $\widetilde A_L$ and time $t-a$. Transfer the smoothed
family to two-row target tables of clock time exactly $t-a$ and
vanishing step variance by Lemma~\ref{lem:comparison}. Apply
\eqref{eq:implement} with the vanishing error choice of $m$.
In the limit,
\[
 \mathcal F(t-a)\le Z+a+\phi(1-e^{-a})+\phi(5dCt\mu).
\]
For the other direction, take two-row sources of clock time exactly
$t+a$ and vanishing variance. Apply Lemma~\ref{lem:grid} to the
source with list $A_L$, smooth and transfer to the given finite
table at time $t$. The scaled source list is contained in
$\widetilde A_L$, so the extra coordinate can be set to zero.
This gives $Z\le\mathcal F(t+a)+\eta_L+a+\phi(1-e^{-a})+
\phi(5dCt\mu)$. The modulus finishes both estimates.
\end{proof}

For example take a binary row with multipliers $1\pm1/M$ and a
uniform row, with $M=L^7$. Use $n=\lfloor\tau M^2\rfloor$ and
add $\omega(1/M^2)$ to~\eqref{eq:critical-error}. All errors tend
to zero for every fixed $\tau>0$. Every bin capacity in this
recursion can be tracked as a rational $e^z$ without logarithms.
The sets are rational polytopes. Since $J_A$ is concave, evaluation
at their root vertices with rational logarithm enclosures suffices.
This supplies an arbitrarily accurate finite evaluation rule. The
worst-case bounds and the number of vertices make this rule expensive.

\subsection{A closed formula for the crossing probabilities}

An explicit scalar calculation gives useful checks on the curve
without high-dimensional polytope operations. Let $\varphi$ denote
the standard normal density and $\overline\Phi=1-\Phi$. Put
\begin{align}
 G(t,z)&=\Phi\left(\frac{t/2-z}{\sqrt t}\right)
        +e^z\Phi\left(\frac{-t/2-z}{\sqrt t}\right),\label{eq:hitting}\\
 m(t)&=1-(2+t/2)\overline\Phi(\sqrt t/2)
                +\sqrt t\,\varphi(\sqrt t/2).\label{eq:area-closed}
\end{align}

\begin{proposition}\label{prop:hitting}
In Theorem~\ref{th:curve} with $\tau>0$, for $z>0$ the maximal
crossing probability $A_n(e^{-z})$ of Section~\ref{sec:small}
converges to $G(\tau,z)$. Consequently
\begin{equation}\label{eq:area-curve}
 m(\tau)\le\mathcal F(\tau)\le
 \min\{1,m(\tau)+\phi(m(\tau))\}.
\end{equation}
\end{proposition}

\begin{proof}
Direct differentiation gives $G(t,0)=1$ and
\[
 G_t=(G_{zz}-G_z)/2
 = zt^{-3/2}\varphi((t/2-z)/\sqrt t)\ge0
 \qquad(z>0).
\]
For $z>0$ the function tends to zero at $t=0$ and to one as
$t\to\infty$. It is decreasing in $z$ there, as follows by
differentiating and using $\overline\Phi(x)\le\varphi(x)/x$ for
$x>0$, obtained by integrating $u\varphi(u)/x$ over $u\ge x$.

Under uniform counting stop at the first $z+\ln U_j\le0$, or at
$n$ if there is no crossing. For fixed $\eta>0$ evaluate
$G(\eta+(n-j)v,z+\ln U_j)$ up to that time. The expected increment
before stopping is at most $O_{\eta,\tau}(v\mu+v^2)$ for any test,
by the same expansion as in Lemma~\ref{lem:comparison} and
$v_x\le v$. The needed derivatives are bounded for time in
$[\eta,\eta+\tau+1]$ and space in $[-1,\infty)$ by the Gaussian
formula. With the largest-variance row throughout, the absolute
expected increment has the same bound. On crossing the overshoot
in log space is at most $2\mu$, so the stopped value is $1+o(1)$
there. Nonnegativity gives the upper limit $G(\tau+\eta,z)$.
For the lower bound use the largest-variance row and shift the
space argument by a fixed $\xi>0$ while keeping the same stopping
rule. The stopped value is then at most one on crossing for large
$n$, and at most $G(\eta,\xi)$ otherwise. Summing the errors,
letting $n\to\infty$, then $\eta\downarrow0$ and $\xi\downarrow0$,
proves the limit.

Integrating under $x=e^{-z}$ gives
$\lim m_n=\int_0^\infty e^{-z}G(\tau,z)\,dz=m(\tau)$.
For the first term integrate by parts, using
$e^{-z}\varphi((\tau/2-z)/\sqrt\tau)
=\varphi((\tau/2+z)/\sqrt\tau)$. The second integral is
$\sqrt\tau\int_{\sqrt\tau/2}^\infty\overline\Phi(y)\,dy$.
The bound $F(x)\ge r_n xA_n(x)$ with $r_n\to1$ gives the lower
estimate in~\eqref{eq:area-curve}. The greedy remainder estimate
of Theorem~\ref{th:small} gives the upper one.
\end{proof}

For example,
\begin{equation}\label{eq:two-points}
 \mathcal F(1/25)/\ln2<0.843,\qquad
 \mathcal F(4)/\ln2>1.2253 .
\end{equation}
These are one-sided bounds for the curve. They bracket the
\emph{value} $c_*$ between two different clock times.
For $\W$ itself $v=1/4$ stays fixed. Substituting $nv$ into the
critical curve would eventually exceed even the certified upper
bound for $c_*$. Section~\ref{sec:integer} keeps the discrete steps.

\subsection{An explicit separation from the crossing area}\label{sec:strict}

The closed expression $m(t)$ misses a positive part of the cost
at \emph{every} finite positive time. The following bounds use
only elementary functions and the Gaussian distribution.

\begin{theorem}\label{th:strict}
For $0<t<\infty$ put
\[
 a_t=\frac{\sqrt t\,e^{-3t}}{8(1+\sqrt t)},\qquad
 \Lambda=\frac18+\frac{\pi^2}{2\ln^2 2},\qquad
 \alpha_t=\frac{\ln 2}{\pi}e^{-\Lambda t}.
\]
In natural units,
\begin{equation}\label{eq:strict-curve}
 m(t)+\frac{a_t^2}{16}\ \le\ \mathcal F(t)\
 \le\ \min\left\{m(t)(2-\ln m(t)),\,1-\frac{\alpha_t^3}{6}\right\}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Prices on a uniform group.}
Let $A(x)=G(t,-\ln x)$ and let $X$ have distribution function
$xA(x)$ on $[0,1]$, extended by continuity at zero. A bounded
continuous nonincreasing function $q$ on this interval gives
\begin{equation}\label{eq:bin-dual}
 \mathcal F(t)\ge\E q(X)
 \quad\text{if}\quad
 \sum_i r_i q(r_i)\le-\sum_i r_i\ln r_i
 \quad\text{whenever } r_i>0,\ \sum_i r_i=1 .
\end{equation}
It suffices to test finite partitions. Indeed apply the condition
to the conditional probabilities in each all-uniform output group
of an optimal finite seed. Then $\mathcal E(p)\ge\E q(S)$.
Integrate $F(x)\ge r_n x A_n(x)$ against $-dq(x)$ and add $q(1)$.
Proposition~\ref{prop:hitting} and bounded convergence prove
\eqref{eq:bin-dual}. Also $\E[-\ln X]=m(t)$.

For $0<a\le1/2$ use
\[
 q_a(x)=-\ln\max(a,x)+
 \begin{cases}
 0,&0\le x\le1-a,\\
 \displaystyle\frac{1-x}{x}\ln\frac a{1-x},&1-a<x<1,\\
 0,&x=1 .
 \end{cases}
\]
Above $1-a$ its derivative is $-x^{-2}\ln(a/(1-x))\le0$.
At most one entry can lie above $1-a$. If it equals $x<1$,
the remaining entries sum to $d=1-x<a$ and contribute slack
$\sum_{i:r_i\ne x} r_i\ln(a/r_i)\ge d\ln(a/d)$, paying the
extra term exactly or with room to spare. The singleton is immediate.
The expected loss from truncating the logarithm below $a$ is
$\int_0^a A(x)\,dx\le aA(a)$. The density of $X$ is at least $A(x)$,
so the gain above $1-a$ is at least
$A(1-a)\int_0^a y\ln(a/y)\,dy=A(1-a)a^2/4$. In particular
\begin{equation}\label{eq:free-cut}
 \mathcal F(t)\ge m(t)+A(1-a)a^2/4-aA(a).
\end{equation}
Take $a=a_t$. Since $-\ln(1-a)\le\sqrt t/7$,
$A(1-a)\ge\Phi(-1/7)>2/5$. Completing the square in the normal
exponential moment gives $\Phi(-u)\le\exp(-ku+k^2/2)$ for $k>0$.
Use $k=3\sqrt t$ and $4\sqrt t$ in the two respective terms
of~\eqref{eq:hitting}. This gives
$A(a)\le2a^3e^{6t}\le a/32$. The lower bound follows since
$1/10-1/32>1/16$.

\smallskip\noindent
\emph{Quantifying the upper gap.}
For $3/4\le x<1$ use the greedy list and its bounding test from
Theorem~\ref{th:transition}, so that
$N_p(x)\ge\E_{\rm u}\lceil U_n-x\rceil$.
Let $\ell=\ln((1+x)/x)\in[\ln2,1]$ and take
\[
 f(u)=\sqrt u\sin\!\left(\frac{\pi\ln(u/x)}{\ell}\right)
 \quad(x\le u\le 1+x),\qquad f(u)=0\quad\text{elsewhere}.
\]
For every $u>0$,
\[
 \frac{\ln2}{2\pi}f(u)\le\lceil u-x\rceil-(u-x).
\]
In the open band this follows from
$\sin(\pi\ln(u/x)/\ell)\le\pi\ln((1+x)/u)/\ell$,
$\ln((1+x)/u)\le(1+x-u)/x$ and $\sqrt u\le\sqrt2$.
Inside the band the uncut sine expression satisfies
\[
 \tfrac12 u^2 f''(u)=-\left(\tfrac18+\pi^2/(2\ell^2)\right)f(u).
\]
For large $n$ a step from the band landing outside it sees a
nonpositive value of the uncut expression. Taylor expansion on
a fixed neighborhood, using conditional mean multiplier one,
variance at most $v_n$ and displacement of the multiplier at most
$\sqrt{s v_n}$, gives a conditional lower bound
$(1-\Lambda v_n)f(U_j)-O_s(v_n^{3/2})$ for the next expected
value. Outside the band use nonnegativity. Iteration gives
$\liminf_n\E_{\rm u} f(U_n)\ge e^{-\Lambda t}f(1)$.
Since $\ln(1/x)/\ell\le1/2$, we have $f(1)\ge2(1-x)$.
Consequently $\liminf_n N_p(x)\ge(1+\alpha_t)(1-x)$.

Integration by parts in~\eqref{eq:size} gives
\[
 N_p(x)+\ln x=\frac{x-F(x)}x-\int_x^1\frac{y-F(y)}{y^2}\,dy .
\]
For the greedy list $F(x)\le x$. Thus
$1-\mathcal E(p)\ge\int_0^1(N_p(x)+\ln x)_+\,dx$.
Use $x=1-z$ with $0<z<\alpha_t<1/4$ and
$-\ln(1-z)\le z+z^2$. Fatou's lemma bounds the limiting lower
gap by at least $\int_0^{\alpha_t}(\alpha_t z-z^2)\,dz
=\alpha_t^3/6$. Optimality and~\eqref{eq:area-curve} give the result.
\end{proof}

\subsection{Bounds at the next order near zero}\label{sec:second}

\begin{proposition}\label{prop:second}
Let $Z$ be standard normal, $c=\sqrt{2/\pi}$ and
$D(h)=(\mathcal F(h^2)-ch\ln(1/h))/h$. Then
\begin{equation}\label{eq:second-order}
 c-\E[|Z|\ln|Z|]\le\liminf_{h\downarrow0}D(h)
 \le\limsup_{h\downarrow0}D(h)\le c(2-\ln c).
\end{equation}
In particular the remainder after the leading term is $O(h)$.
\end{proposition}

\begin{proof}
Use $X,A$ at time $t=h^2$ from the preceding proof and let
$Y=(1-X)/h$. For fixed $y>0$, the tail
$(1-hy)A(1-hy)$ converges to $2\Phi(-y)$ as $h\downarrow0$.
For $0\le hy<1$ it is at most $2\exp(-(y-h/2)_+^2/2)$
by~\eqref{eq:hitting} and $-\ln(1-hy)\ge hy$.
It vanishes for $hy\ge1$. Thus all positive moments converge
and $\E[Y\ln Y]\to\E[|Z|\ln|Z|]$.
By~\eqref{eq:area-closed}, $m(h^2)=ch+O(h^2)$. Moreover
\[
 m(h^2)-h\E Y=\int_0^1 (1-x)A(x)\,dx=O(h^2).
\]
Indeed on $x\ge1/2$ use $A(x)\le2xA(x)$ and the tail bound,
and on $x<1/2$ use monotonicity and the bound at $1/2$.
Hence $\E Y=c+O(h)$.

Write $H_b(x)=-x\ln x-(1-x)\ln(1-x)$ with continuous endpoints.
For $0<a<1/2$ the following price satisfies~\eqref{eq:bin-dual},
\[
 Q_a(x)=
 \begin{cases}
 H_b(a),&x\le1-a,\\
 \big(H_b(x)-(1-x)H_b(a)\big)/x,&x>1-a .
 \end{cases}
\]
The branches agree and the upper derivative is
$(\ln(1-x)+H_b(a))/x^2\le0$. If all parts are at most $1-a$,
concentration into $1-a,a$ minimizes entropy by concavity.
Otherwise the total price is the binary entropy of the largest
part, a lower bound by merging all others.

Choose $a=\sqrt h$. The event $hY\ge a$ has exponentially small
probability in $1/h$. On its complement put $d=hY$ and expand
\[
 Q_a(1-d)=d(1-\ln d)
       +O\big(d^2(1+|\ln d|)+dH_b(a)\big).
\]
The expected error is $o(h)$ by the moment bounds, and the
complementary event contributes $o(h)$ to both bounded expressions.
Thus $\E Q_a(X)=ch\ln(1/h)+h(c-\E[|Z|\ln|Z|])+o(h)$.
The upper estimate follows by expanding
$m(h^2)(2-\ln m(h^2))$ from~\eqref{eq:strict-curve}.
\end{proof}

\section{An integer formula for the fixed binary constant}\label{sec:integer}

The same bin description yields an exact representation at fixed
bias if we keep the integer lists until the root. We give a formula
using only counts and a scalar supporting direction. This also
controls the size of the computation needed for prescribed accuracy.

\subsection{Why the order of convexification matters}

Take two sizes $3/10$ and $4/10$ for one use of $\W$. Multiply
normalized capacities and sizes by ten. In total count coordinates
$(i,j)$, the uniform row packs into bins of capacities $10,10$,
and the biased row into bins of capacities $5,15$.
The first row permits $(4,2)$ and $(2,3)$, the second permits
$(5,1)$ and $(1,4)$. Each pair averages to $(3,5/2)$. Yet every
integer count vector feasible for both rows satisfies
\[
 2i+3j\le13 .
\]
Indeed the maximum feasible $i$ for $j=0,1,2,3,4$ is respectively
$6,5,3,2,0$, by splitting $j$ between the two bins of each row.
Thus the common convex relaxation includes a point outside even
the convex hull of the simultaneous integer choices. This example
concerns feasible partial lists. It does not by itself show a gap
in the entropy optimum.

\subsection{A hierarchy of finite count sets}

For a fixed list $A$ let $I_0(u)$ consist of all count vectors
$m\in\mathbb Z_{\ge0}^d$ with $\sum_i a_i m_i\le u$. Define
\begin{equation}\label{eq:integer-sets}
 I_{j+1}(u)=
 \big(I_j(u)+I_j(u)\big)\cap
 \big(I_j(u/2)+I_j(3u/2)\big).
\end{equation}
Addition here means ordinary set addition, with no convex hull.
Write
\[
 P_j^A=\operatorname{conv}\{(a_i m_i/2^j)_i:m\in I_j(1)\},
 \qquad P_\infty^A=\bigcap_{j\ge0}P_j^A .
\]
These are sets of mass vectors. For the rest of this section
write $\delta_j=\rho^j/(2(1-\rho))$ with $\rho$ as in
Theorem~\ref{th:extension}.

\begin{lemma}\label{lem:integer}
The sets $I_j(1)$ give exactly the feasible partial seed counts at
sizes $a_i/2^j$ for $\W$. The polytopes $P_j^A$ are decreasing and
every $x\in P_j^A$ has a $y\in P_\infty^A$ with $0\le y\le x$ and
$\sum_i(x_i-y_i)\le\delta_j$, uniformly over all finite lists.
\end{lemma}

\begin{proof}
With $j$ steps left, a child splits off an integer sublist for each
output. The uniform multipliers are $1,1$ and the biased multipliers
are $1/2,3/2$. For each request the same parent list must be
partitioned. Conversely two partitions with the same total counts
can be joined by matching labels of each type independently. This
proves~\eqref{eq:integer-sets} by induction. The uniform choice gives
$P_{j+1}^A\subseteq P_j^A$ by averaging.

Each $P_j^A$ is closed under coordinatewise decreases. Indeed,
deleting labels preserves feasibility. For a convex combination
representing $x$, retain each label of type $i$ independently with
probability $y_i/x_i$ if $x_i>0$ and zero otherwise. For any
$0\le y\le x$ the resulting mean is $y$ and is a convex combination
of feasible vectors. The same closure holds for the intersection
$P_\infty^A$.

For one extension use two copies at half weight and reserve the
copy bit for the first uniform request as in
Theorem~\ref{th:extension}. At an all-biased prefix $h$ of length
$j$, the available mass is at most $q_h$. Pack these copies in any
order into successive capacities $q_h/4$ and $3q_h/4$. Discard a
whole copy if its interval straddles the boundary. This removes
at most $\min(q_h,2^{-j})/2$ in that group. Discard the corresponding
seed labels globally. All other input words still satisfy their
capacity constraints. Hence the total mass lost is at most
$\rho^j/2$ and no coordinate increases. Taking convex combinations
preserves this estimate. Iteration and compactness give the asserted
point in the intersection.
\end{proof}

\begin{theorem}\label{th:integer}
For integers $L\ge8$ use the quadratic grid
$Q_L=((i/L)^2)_{i=1}^L$. For a list $A$ and $0<\lambda\le1$ write
$p_A(\lambda)=((\ln(a_i/\lambda))_+)_i$. Extend support functions
to all nonnegative directions by homogeneity. Then
\begin{equation}\label{eq:integer-exact}
 \boxed{\displaystyle
 c_*=\frac1{\ln 2}\inf_{\substack{L\ge8\\0<\lambda\le1}}
 \left[\lambda-\ln\lambda-
 h_{P_\infty^{Q_L}}\big(p_{Q_L}(\lambda)\big)\right].}
\end{equation}
For a finite evaluation let
$V_{j,L}=\min_{m\in I_j(1)}J_{Q_L}((a_i m_i/2^j)_i)$,
using the list $Q_L$. Put $\xi_L=8/L+\phi(8/L)$. Then
\begin{equation}\label{eq:integer-effective}
 V_{j,L}-\xi_L\le c_*\ln 2\le V_{j,L}+\delta_j\ln2.
\end{equation}
All the states in this calculation are integer vectors indexed by
depth and rational bin capacity. They do not enumerate response
trees or require an oracle for a finite entropy optimum.
\end{theorem}

\begin{proof}
For a grid partial list, greedy completion bounds the actual
optimum by $V_{j,L}$ in natural excess units. In the other direction
start from an optimal seed. For $S=2^j p_Z(Z)$ the tail estimate
in Lemma~\ref{lem:grid} gives
\[
 \E S^{-1/2}\le 1+\int_1^\infty e\,t^{-2}\,dt=1+e .
\]
Round each size $S$ down to $(\lfloor L\sqrt S\rfloor/L)^2$,
discarding zeros. The lost fraction of each atom is at most
$2/(L\sqrt S)$, hence the total loss is at most $8/L$. Decreasing
a size from $x$ to $y$ in $[0,1]$ increases $-x\ln x$ by at most
$x-y$ since its derivative is at least $-1$. Division by $2^j$
and summation give
$c_j\ln 2\le V_{j,L}\le c_j\ln 2+\xi_L$.
Now use~\eqref{eq:modulus}.

By concavity the finite minimum is unchanged on taking the convex
hull at the root. As $j\to\infty$ it increases to the minimum on
$P_\infty^{Q_L}$ by compactness. Sending $L\to\infty$ gives
$c_*\ln 2$ as the infimum of these minima. For $0\le r\le1$,
$\phi(r)=\inf_{0<\lambda\le1}(\lambda-r\ln\lambda)$ by direct
minimization. Substitute in $J_A$ and interchange the two infima.
Negative supporting coordinates may be set to zero by downward
closure. This proves~\eqref{eq:integer-exact}.
\end{proof}

For completeness, one can take $j=O(\ln(1/\varepsilon))$ and
$L=O(\ln(1/\varepsilon)/\varepsilon)$ for error $\varepsilon$ in
bits. Indeed $\xi_L=O((1+\ln L)/L)$ and $\delta_j$ decays
geometrically. At depth $k$ the bin capacity has form $3^b/2^a$
with $0\le b\le a\le k$, so only $O((j+1)^3)$ subproblems occur.
Every count is at most $L^2 3^j$. Enumerating pair sums and
intersecting by sorting therefore costs at most
\[
 \exp\!\left(O\big(\varepsilon^{-1}\ln^2(1/\varepsilon)\big)\right)
\]
bit operations even with direct enumeration. The rational capacities
and counts have $O(j+\ln L)$ bits. For the objective, enclose the
logarithms of the rational sizes and nonzero remainders to additive
error $O(\varepsilon)$ by power-of-two reduction and the odd-power
series. Their weights sum to one, so taking the minimum of the lower
and upper endpoints controls the error without exact comparisons of
transcendental numbers. This bound is an existence guarantee and
remains too large for high precision.

As a small exact example take $A=(1,1/2,1/4)$ and $j=2$.
The minimal $J_A$ equals $(3/4)\ln 2$ and one optimal count vector
is $(2,2,4)$. These eight atoms carry all the mass. Their probabilities
are the greedy two-step list in Appendix~\ref{sec:finite-witness}.
The companion program \texttt{checks/critical.py} verifies this
grid minimum, the fractional obstruction and~\eqref{eq:two-points}.

The grid minimum here is strictly above the unrestricted optimum.
To check this without an optimality theorem, take seven atoms
of weights $(4,3,3,2,2,1,1)/16$. The following strings give the
response to the last request of each input prefix, in atom order,
with input zero denoting the biased row.
\[
 \begin{array}{cc@{\qquad}cc@{\qquad}cc}
 x_1&Y_1&x_1x_2&Y_2&x_1x_2&Y_2\\ \hline
 0&1110100&00&1011101&01&0110011\\
 1&0110011&10&1110100&11&0011101
 \end{array}
\]
In output order $00,01,10,11$, summing these weights for inputs
$00,01,10,11$ gives, respectively, the numerators
$(1,3,3,9)$, $(2,2,6,6)$, $(2,6,2,6)$ and $(4,4,4,4)$
over $16$. The first response depends only on $x_1$ and the atom.
The entropy is $13/4-(3/8)\log 3<11/4$ bits since $3^3>2^4$.
The strict comparison needs only feasibility of this list.
The program \texttt{checks/certificate.py} replays the sixteen
equalities and detects every single-bit change in the strings.

\subsection{Exact reduction to cumulative counts}\label{sec:frontier}

Order the types by decreasing size $a_1>\cdots>a_L>0$. Replace
$m$ by its cumulative counts $M_i=\sum_{k\le i}m_k$. These
nondecreasing integer profiles are ordered coordinatewise. Write
$\operatorname{Max}$ for the set of undominated profiles and
$X\wedge Y$ for the coordinatewise minimum of two profiles.

\begin{proposition}\label{prop:frontier}
At every subproblem it suffices to retain the maximal profiles.
For each row add the two child frontiers in all pairs and take
$\operatorname{Max}$, obtaining sets $B,C$. The new frontier is
\[
 \operatorname{Max}\{X\wedge Y:X\in B,\ Y\in C\}.
\]
At the root the exact minimum of $J_A$ for the given size list
is attained among the maximal profiles and their truncations
that delete all types smaller than a cutoff, including the empty
list.
\end{proposition}

\begin{proof}
For two profiles $X\le Y$, the $k$th largest atom of $X$ fits in
the position of the $k$th largest of $Y$ whenever the former
exists. Shrinking or deleting atoms preserves every feasibility
constraint. The same holds for a sum of child sets by inheriting
the child assignment. Every sum is dominated by one formed from
maximal profiles, and the common lower profiles of two profiles
are exactly those below their minimum. This proves the recursion.

The objective need not be monotone for this order. Use the
scalar representation of $\phi$ in Theorem~\ref{th:integer}.
For fixed $\lambda$, minimizing the affine objective amounts
to maximizing the sum with coefficients
$a_i\ln(a_i/\lambda)/2^j$ on $m_i$. Discarding the nonpositive
suffix changes this to a maximum with coefficients
\[
 d_i=2^{-j}a_i(\ln(a_i/\lambda))_+,\qquad d_{L+1}=0.
\]
These are nonincreasing. Summation by parts gives
$\sum_i d_i m_i=\sum_i(d_i-d_{i+1})M_i$, which is maximized
on the frontier. A cutoff then attains that score with the
original signed coefficients. Taking the infimum over $\lambda$
proves the result, since there are only finitely many truncations.
\end{proof}

Even for one use, restricting the objective to maximal profiles
alone can fail. Take $A=(1,1/8)$. At most one unit atom fits
the biased row. With this atom present, eight small atoms fit
the remaining space under both rows, and without it sixteen fit.
Thus the maximal profiles are $(1,9)$ and $(0,16)$, of costs
$(3/2)\ln2$ and $3\ln2$ respectively. Truncating the first list
to the unit atom gives
\[
 J_A((1/2,0))=(1+\ln2)/2<\min\{1,(3/2)\ln2\},
\]
since $1/2<\ln2<1$. This is the minimum for this list of sizes
by Proposition~\ref{prop:frontier}, including the empty truncation
of cost one. These costs include the bound for greedy completion.

\subsection{Rounding with an error bound}\label{sec:rounding}

Fix $0<\theta\le1$. Starting at $b_0=0$ put
$b_{k+1}=\lfloor(1+\theta)b_k\rfloor+1$. Round each cumulative
count down to the last $b_k$ it reaches. A nonnegative integer
$x$ rounds to at least $x/(1+\theta)$. At a leaf enumerate only
nondecreasing profiles on this grid whose successive differences
meet the capacity constraint, retaining the maximal ones. At an
internal node use Proposition~\ref{prop:frontier}, rounding each
minimum once before pruning. Evaluate the true objective on all
root truncations as above and denote the smallest result by
$\widehat V_{j,L}$ for the quadratic size grid.

\begin{theorem}\label{th:rank-rounding}
For $0<\delta<1$ we have
\begin{equation}\label{eq:rank-rounding}
 0\le\widehat V_{j,L}-V_{j,L}
 \le\delta+(j+1)\theta\ln(1/\delta)=:\eta .
\end{equation}
Thus
$\widehat V_{j,L}-\xi_L-\eta\le c_*\ln2
 \le\widehat V_{j,L}+\delta_j\ln2$.
For additive error $\varepsilon$ in bits the resulting upper
bound on bit complexity is
\begin{equation}\label{eq:rank-work}
 \exp\!\left(O\left(
 \varepsilon^{-1}\ln(1/\varepsilon)\ln\ln(1/\varepsilon)
 \right)\right)\quad(\varepsilon\downarrow0).
\end{equation}
\end{theorem}

\begin{proof}
Every retained profile is feasible by downward closure.
Conversely, with $j$ steps left each exact profile has a retained
representative at least $(1+\theta)^{-(j+1)}$ times as large
in every cumulative coordinate. At a leaf this follows by
rounding. At the next level represent the same exact parent
profile by two child sums, one per row. The inductive factor is
preserved by each sum and their minimum. Rounding costs one more
factor, and pruning only improves domination.

Take an optimal exact profile of residual mass $r$. Set
$\lambda=\max(r,\delta)$ in its affine objective. The increase
over $J$ is at most $\delta$, since for $r<\delta$ it equals
$\delta-r+r\ln(r/\delta)$ by continuity at zero. Dropping
nonpositive terms of the score can only help. By summation by
parts its positive score on the representative retains at least
the stated fraction. This score on the exact profile is at most
$\ln(1/\delta)$ because its total normalized mass is at most one.
Use $1-(1+\theta)^{-(j+1)}\le(j+1)\theta$ and truncate the
representative at $\lambda$. Its true objective is at most this
affine estimate, proving~\eqref{eq:rank-rounding}.

All cumulative counts are at most $B=L^2 3^j$ by the capacity
bound. The grid up to $B$ has $g=O(\theta^{-1}\ln(B+1))$ entries.
There are at most $\binom{L+g}{L}$ nondecreasing profiles per
subproblem. Forming both sets of sums, taking all pairwise minima
and testing dominance cost a fixed polynomial in this bound,
$L$, $j$ and the bit lengths, even by direct comparisons.
For $R=\ln(1/\varepsilon)$ take
\[
 j=\Theta(R),\quad L=\Theta(R/\varepsilon),\quad
 \delta=\Theta(\varepsilon),\quad
 \theta=\Theta(\varepsilon/R^2)
\]
with suitable constants and dyadic rounding of the last two
parameters. Then $g=O(R^3/\varepsilon)$ and the logarithm of the
binomial bound is at most $L\ln(e(1+g/L))=O(L\ln R)$.
The previous logarithm enclosures suffice at the root, proving
\eqref{eq:rank-work}.
\end{proof}

For $A=(1,1/2,1/4)$ and $j=3$ there are $625$ feasible count
vectors and $45$ maximal profiles. Their truncations give $90$
distinct candidates in total. With $\theta=1/4$ the rounded
recursion retains six root profiles. The program
\texttt{checks/ranks.py} checks the coverage and truncations on
twelve small problems and both uniform-group price inequalities
on partitions of twenty units. The six profiles illustrate state
reduction only. The error bound at this coarse resolution is large.

\section{A finite-state extension and further questions}\label{sec:questions}

The tree argument also applies when both parties know a finite state
$s$, the requested row is $W_{s,x}$, and the new state is a deterministic
function $s'=f(s,x,y)$. In~\eqref{eq:exact} the factors now use the
states along the prescribed path. Denote the cost from initial state
$s$ by $C_n(s)$. The following sufficient condition gives a common rate.

\begin{proposition}
Suppose a number $\gamma$ and a real function $b$ on the states satisfy
\[
 \gamma+b(s)=\max_x\bigl\{H(W_{s,x})+\E[b(s')\mid s,x]\bigr\}
 \quad\text{for every }s .
\]
Then $C_n(s)=n\gamma+O(\sqrt n)$ uniformly over initial states.
\end{proposition}

\begin{proof}
Put $\Delta=\max b-\min b$. For a transition from $s$ under $x$ let
\[
 J=-\log W_{s,x}(Y)+b(s')-b(s),\qquad
 v_b=\max_{s,x}\Var(J\mid s,x).
\]
This variance bound is finite on the positive transitions. Under
any test, the conditional mean of $J_j$ at step $j$ is at most
$\gamma$, with equality for a maximizing input. Telescoping gives
$I_\sigma=\sum_{j=1}^n J_j+b(s_1)-b(s_{n+1})$. The maximizing test
therefore has expected information at least $n\gamma-\Delta$.
For every test, centering the $J_j$ as in Section~\ref{sec:profile}
bounds the tail at $n\gamma+\Delta+a$ by $\min(1,nv_b/a^2)$ for
$a>0$. Here $\gamma\ge0$ by the hypothesis at a minimizer of $b$.
Theorem~\ref{th:profile} applies to the state-dependent tree since
its proof uses only copying and summing. Integrating gives
\[
 n\gamma-\Delta\le C_n(s)
 \le n\gamma+\Delta+2\sqrt{nv_b}+\log e .\qedhere
\]
\end{proof}

\subsection*{Further questions}

Can one evaluate the variational formula~\eqref{eq:curve}
in closed form beyond the bounds of Theorem~\ref{th:strict}?
Does $D(h)$ in Proposition~\ref{prop:second} have a limit?
Can one characterize every possible limiting ranked law at a
positive finite critical time? Is $\mathcal F$ strictly
increasing there? The error estimate in Theorem~\ref{th:multi}
also leaves open the optimal exponent for several nonuniform rows.

Both~\eqref{eq:series} and~\eqref{eq:integer-exact} determine $c_*$
with an explicit approximation procedure. A closed form and a
practical high-precision evaluation remain open.
Can one avoid forming all pair sums even on the reduced
frontiers of Proposition~\ref{prop:frontier}?
A separate question is how economically one can represent a simulator
with near-minimal entropy. The full tree in Section~\ref{sec:tree}
can grow exponentially with the horizon, even when the excess entropy
is bounded.

\section*{Computations and use of AI}
The appendices specify the arithmetic needed to reproduce the bounds.
The companion software uses integers and rational intervals. Lean~4
verifies selected steps, including the walk calculation, the weighted
credit sums, the elimination of residual masses, and the propagation
of errors in the critical limit. The proofs of the analytic estimates
and the interpretation of the numerical inputs as feasible channel
strategies remain in the text.

OpenAI's Codex was used extensively in developing the
mathematical arguments, drafting and revising the text, writing the
numerical checks and Lean proofs, and checking the exposition.

\appendix
\section{Lower bounds from shared prefixes}\label{sec:lower-app}

Throughout this appendix we use the channel probabilities for
$\W$. We first prove a constraint on a pair of tails, then use
a potential to test all atoms sharing an output prefix. A stopping
rule combines these estimates over multiple prefixes.

\subsection{A constraint from a shared prefix}\label{sec:prefix}
The walk bound controls each atom separately. A fair continuation
imposes a further constraint on the collection of atoms that share
a prefix.

Fix a horizon $N$ and run the biased row throughout. Let $\eta_k$
be the output prefix of length $k$, with probability $q_{\eta_k}$.
Write
\[
 \widehat U_k=2^k q_{\eta_k},\quad
 m_k=\min_{0\le i\le k}\widehat U_i,\quad V=m_N,\quad R=2^N p_Z(Z).
\]
Here $\widehat U_0=1$. Each step multiplies $\widehat U$ by $1/2$ or
$3/2$ with probabilities $1/4$ and $3/4$, respectively.
Change the requests after step $k$ to fair ones. Each seed retains
its first $k$ outputs and reaches a leaf of mass
$q_{\eta_k}2^{-(N-k)}$. Hence $R\le m_k$ for every $k$.
Since $-\log V=M_N$, we have the decomposition
\begin{equation}\label{eq:split}
 H(Z)-N=L_N+\E\log(V/R).
\end{equation}

Fix a prefix $\eta=\eta_k$. Write $\PP_\eta,\E_\eta$ for the
conditional seed law and expectation, and put
\[
 m=m_k,\qquad w=\widehat U_k/m=d+\beta,\qquad
 d=\lfloor w\rfloor\ge1,\qquad r=R/m\le1 .
\]
We use only prefixes with $0<\beta<1$.

\begin{lemma}\label{lem:pair}
For $\beta<t<w/(d+1)$ and $s=(w-t)/d$,
\begin{equation}\label{eq:pair}
 \PP_\eta(r>t)+\beta\PP_\eta(r>s)\le 1+\frac{\beta(d-1)}{w}.
\end{equation}
\end{lemma}

\begin{proof}
Group the seeds by their complete output leaf under the fair
continuation. In each group the scaled masses $r$ sum to
$2^Nq_\eta 2^{-(N-k)}/m=w$.
Since $s>w/(d+1)>t$, at most $d$ masses exceed $s$. If exactly $d$
do, all the remaining masses together weigh less than $w-ds=t$.
Thus, summing over the atoms in that group,
\[
 \sum r\big(\ind_{\{r>t\}}+\beta\ind_{\{r>s\}}\big)
 \le d(1+\beta)=w+\beta(d-1).
\]
If fewer do, the first term sums to at most $w$ and the second to
at most $\beta(d-1)$. Divide by $w$ and average over the groups.
The conditioning event $\eta$ is unchanged by the choice of suffix.
\end{proof}

Let $C(x)=\PP(V>x)$ and $D_\eta(x)=\PP_\eta(V/m>x)-\PP_\eta(r>x)$.
The latter is nonnegative. Under the biased continuation, $V/m$ has
conditional law $\min(1,wV'_{N-k})$, where $V'_j$ is the minimum of a
fresh product through step $j$. For $0<x<1$ this gives
$\PP_\eta(V/m>x)\ge C(x/w)$, since extending the product to $N$
steps can only lower its minimum. By Lemma~\ref{lem:pair},
\[
 D_\eta(t)+\beta D_\eta(s)\ge
 \left[C(t/w)+\beta C(s/w)-1-\beta(d-1)/w\right]_+ =: B_w(t).
\]
For instance, three common outcomes followed by one rare outcome
give $w=27/16$. At $s=9/10$ the two arguments of $C$ are $7/15$
and $8/15$. At $N=512$ the right side exceeds $0.057$, as verified
in Appendix~\ref{sec:prefix-check}. Thus the assignment $R=V$
cannot attain the walk bound.

To turn this obstruction into entropy, split $[\beta,1]$ at
$w/(d+1)$ and substitute $s=(w-t)/d$ in the upper part. This gives
\begin{align}
 \E_\eta\int_{m\beta}^{m}\ind_{\{R\le z<V\}}\frac{dz}{z\ln 2}
 &=\int_\beta^1 D_\eta(x)\frac{dx}{x\ln 2}\notag\\
 &\ge\int_{\beta}^{w/(d+1)}
 B_w(t)\min\left(\frac1t,\frac{1}{\beta(w-t)}\right)\frac{dt}{\ln 2}
 =:\Gamma(w).\label{eq:paired-integral}
\end{align}
Indeed the two integrands after substitution have coefficients
$1/t$ and $1/(w-t)$ before division by $\ln 2$.

\subsection{Disjoint intervals and a restart rule}
Choose a finite set $\mathcal A$ of nonintegral states $w>1$,
an integer scale $Q>0$ and integers $0\le G(w)\le Q\Gamma(w)$
for $w\in\mathcal A$. We may select prefixes through time $H\le N$,
including time $H$ itself. On selecting a prefix, charge the interval
$[m\beta,m]$ in~\eqref{eq:paired-integral}. Wait until the product
first falls to or below $m\beta$ before selecting another prefix.
At this crossing $m$ has decreased and the state $w$ is again $1$.
The waiting time therefore has the law
\[
 T_w=\inf\{i\ge1:\widehat U'_i\le\beta/w\},
 \qquad h_i(w)=4^i\PP(T_w=i),
\]
with $\widehat U'$ a fresh biased product. The integer $h_i(w)$
counts first crossings with weight three for each common move.

\begin{proposition}\label{prop:prefix}
For $a$ steps left before the selection deadline, define the skip value
$\mathcal S_0(w)=0$ and, for $a\ge1$,
\[
 \mathcal S_a(w)=\left\lfloor
 \frac{b_{a-1}(\max(1,w/2))+3b_{a-1}(3w/2)}4
 \right\rfloor .
\]
For $a\ge0$ set $b_a(w)=\mathcal S_a(w)$ outside $\mathcal A$, and inside it set
\begin{equation}\label{eq:restart}
 b_a(w)=\max\left\{\mathcal S_a(w),\,
 G(w)+\sum_{i=1}^{a}\left\lfloor\frac{h_i(w)b_{a-i}(1)}{4^i}\right\rfloor
 \right\}.
\end{equation}
Then $c_*\ge c_N\ge L_N+b_H(1)/Q$.
\end{proposition}

\begin{proof}
At each eligible prefix take an action giving the maximum in this
recursion. A skip uses the next biased output if time remains.
A selection earns the stated conditional lower bound even if no
crossing occurs by the deadline. At a crossing the future output law
is again the biased product. Induction on $a$ shows that the expected
sum of the selected $G(w)$ is at least $b_H(1)$, since each rounding
is downwards.

On every path the selected intervals have disjoint interiors.
Their integrals sum to at most $\log(V/R)$, the integral over all
positive $z$. Each selection event is determined at its prefix, so
we can apply~\eqref{eq:paired-integral} there before summing
expectations. This uses no independence between $R$ and subsequent
outputs. Now use~\eqref{eq:split} and monotonicity.
\end{proof}

\subsection{A potential for all the atoms in one leaf}\label{sec:potential}

The two thresholds in Lemma~\ref{lem:pair} constrain two tails of the
atom law. We can instead test that law against one function of the
atom size. The new function uses the entire interval $[\beta,1]$.
In this subsection $m$ continues to denote the running minimum.
Write $w=d+\beta$, $1/2\le\beta<1$, and set
\[
 b=\frac{w}{d+1},\qquad \lambda=\ln(b/\beta),\qquad
 K_w=w\lambda .
\]
Assume $K_w\le d$. Use natural logarithms in the function
\begin{equation}\label{eq:potential}
 g(x)=\begin{cases}
 0,&0\le x\le\beta,\\
 x\ln(x/\beta),&\beta<x\le b,\\
 (K_w-g(w-dx))/d,&b<x\le1.
 \end{cases}
\end{equation}
The last line only calls the first two lines. Put $f(x)=g(x)/x$
for $x>0$ and $f(0)=0$.

\begin{lemma}\label{lem:potential}
For $0<r\le v\le1$ we have
$0\le f(v)-f(r)\le\int_\beta^1\ind_{\{r\le z<v\}}\,dz/z$.
If $0\le x_i\le1$ and $\sum_i x_i=w$, then
\begin{equation}\label{eq:leaf-potential}
 \sum_i g(x_i)\le K_w .
\end{equation}
\end{lemma}

\begin{proof}
The branches agree at $b$ because $(d+1)g(b)=K_w$.
On $(b,1)$, put $t=w-dx$. Then $g'(x)=1+\ln(t/\beta)$
and $g''(x)=-d/t<0$. The function $xg'(x)-g(x)$ decreases there
to $1-K_w/d\ge0$. Hence $xf'(x)=g'(x)-f(x)\ge0$ and
$f(x)\ge f(b)=\lambda$. As $t\le b$, this also gives $xf'(x)\le1$.
Below $b$ the derivative bound follows directly from the formula.
Integration proves the first claim.

For the second, let $j$ entries exceed $b$, so $j\le d$.
The mass $v_0$ of the remaining entries lies between $(d-j)b$
and $(d-j+1)b$. The lower bound follows from
$v_0\ge w-j\ge(d-j)b$ and the upper bound from $w=(d+1)b$.
On $[0,b]$ the function $g$ is convex and vanishes at zero.
For a fixed sum the largest total on this interval is achieved by
filling entries to $b$ one at a time, leaving at most one partial
entry. This follows by shifting mass from the smaller to the larger
of any two partial entries. We may take $d-j$ full entries and one
of size $t=v_0-(d-j)b$. In fact $t\ge\beta$ since
$w-j-(d-j)b=\beta+(d-j)(1-b)$.
The $j$ original large entries and the $d-j$ full entries are all
in $[b,1]$, where $g$ is concave. Thus the total is at most
$d g((w-t)/d)+g(t)=K_w$. We may work with finite seeds by
Section~\ref{sec:intro}. For a countable list only finitely many
entries exceed $\beta$, and the tail of sufficiently small total
mass can be combined into a single entry below $\beta$.
\end{proof}

Apply~\eqref{eq:leaf-potential} in each group in the proof of
Lemma~\ref{lem:pair}. The law inside a group weights an atom of size
$r$ by $r/w$, so $\E_\eta f(r)\le K_w/w=\lambda$. By monotonicity
and the fresh-product comparison in Appendix~\ref{sec:prefix},
$\E_\eta f(V/m)\ge\E f(\min(1,wV'))$, where $V'$ has the full
$N$-step minimum law. The first part of Lemma~\ref{lem:potential}
therefore permits the following replacement for $\Gamma(w)$
in Proposition~\ref{prop:prefix}.
\begin{equation}\label{eq:improved-gain}
 \Gamma_{\rm pot}(w)=
 \frac{[\E f(\min(1,wV'))-\lambda]_+}{\ln 2}.
\end{equation}
The interval charged is still $[m\beta,m]$. The two estimates are
alternatives for that interval and cannot simply be added.

\subsection{Choosing a second prefix by stopping}\label{sec:nested}

The unused derivative of a potential can be allocated after seeing
more outputs. Fix a selected state $w=d+\beta$ as in
Appendix~\ref{sec:potential}, and retain the same running minimum
$m$. Write $f_w$ for the potential there and $b=w/(d+1)$. Put
\[
 \psi_w(x)=\ln(x/b)-\frac{w-dx}{dx}\ln\frac b{w-dx}
 \qquad(b\le x\le1).
\]
For a descendant reached before the biased product returns to
or below $m$, let $u$ be the current product divided by $m$,
$e_u=\lfloor u\rfloor$ and $a=\max(b,u-e_u)$. Use the function
\[
 q(x)=
 \begin{cases}
 0,&0\le x\le a,\\
 \psi_w(x)-\psi_w(a),&a<x\le1 .
 \end{cases}
\]

\begin{lemma}\label{lem:nested}
A stopping rule may select one such descendant. In addition to the
parent gain we can credit the following conditional amount in bits
\begin{equation}\label{eq:convex-credit}
 \frac{1}{\ln2}\left[
 \E q(\min(1,uV'))-\frac{e_u}u q(1)\right]_+ .
\end{equation}
Alternatively one may use~\eqref{eq:convex-credit} alone at the
parent, setting $u=w$, $b=1/2$ and $\psi_w(x)=\ln(x/b)$.
\end{lemma}

\begin{proof}
On $[b,1]$ we have
\[
 x\psi_w'(x)=\frac{w}{dx}\ln\frac b{w-dx}=1-x f_w'(x),
 \qquad (x\psi_w(x))''=\frac1x+\frac d{w-dx}.
\]
Thus $q$ is nondecreasing, $xq(x)$ is convex, including at the
join, and the logarithmic derivative of $f_w+q$ lies in $[0,1]$.
At the descendant the fair continuation partitions the scaled
atoms into groups of total $u$. Convexity bounds the sum of
$xq(x)$ in each group by filling $e_u$ entries to one and putting
the residue in one entry. The residue contributes zero.
Hence the conditional mean of $q(r)$ is at most $e_u q(1)/u$.
The fresh minimum comparison of Appendix~\ref{sec:prefix} gives
the other term. We can skip a nonpositive credit.

On a path with a selected descendant, the two differences of
potentials together use at most the integral on $[m\beta,m]$.
Both selection events are determined at their respective prefixes.
Conditional expectation at each prefix and then summation are
therefore valid even though the descendant choice depends on the
intervening outputs. No descendant is selected after a return to
$m$, so the restart at $m\beta$ is unchanged. In the alternative
calculation $q(x)=(\ln(x/\beta))_+$ for $x>0$ uses the interval
alone. The same convexity and group argument applies.
\end{proof}

\section{Upper bounds from packing response trees}\label{sec:dyadic}

We first work with levels indexed by nonnegative integers $b$.
We restrict the seed probabilities to $a_b=2^{-n-b}$ for $0\le b\le n$. For $\W$ all leaf masses are integer
multiples of $a_n=4^{-n}$. We use a sequence of integer packing
problems to obtain a single feasible seed law across these scales.

\subsection{Packing equal weights}
For a residual table $r$ and a unit $a>0$, let $K_a(r)$ be the largest
number of plans of weight $a$ that can be removed while preserving
nonnegative residual masses. Repetitions are permitted.

\begin{lemma}\label{lem:pack}
The equal-weight capacity satisfies
\begin{equation}\label{eq:pack}
 K_a(r)=\min_\sigma \sum_{\ell\in L_\sigma}
                  \left\lfloor r_\ell/a\right\rfloor .
\end{equation}
\end{lemma}

\begin{proof}
A leaf admits $\lfloor r_\ell/a\rfloor$ copies. At an output node,
capacities add because a plan chooses just one child. At an input node
the minimum of the child capacities is attainable. Keep that many
plans in each child, number them, and join the plans with the same
number across all children. A larger collection would exceed the
capacity of some child. This bottom-up recursion is also the recursion
for the right side of~\eqref{eq:pack}, since a test chooses one input
and retains all outputs.
\end{proof}

Starting at $b=0$, remove as many plans of weight $a_b$ as possible,
then pass to $b+1$. Write $\{z\}=z-\lfloor z\rfloor$. After level $b$
the remaining mass is
\begin{equation}\label{eq:remainder}
 R_{n,b}=1-a_bK_{a_b}(q)
     =\max_\sigma\sum_{\ell\in L_\sigma}
                  a_b\frpart{q_\ell/a_b}.
\end{equation}
Indeed, if the previous levels have removed mass $s$, each removed
weight is a multiple of $a_b$. Thus $r_\ell=q_\ell-a_b m_\ell$ for
integers $m_\ell\ge0$. Every test meets each removed plan once, so
$\sum_{\ell\in L_\sigma}m_\ell=s/a_b$ for every $\sigma$. All sums
in~\eqref{eq:pack} decrease by this same integer, regardless of the
plans chosen at the earlier levels.
The total removed through level $b$ is therefore $a_bK_{a_b}(q)$.
Equation~\eqref{eq:remainder} follows because the original masses sum
to one on each test. At level $n$ all fractional parts vanish.
Thus $R_{n,n}=0$ and every residual leaf mass is zero. The collected
plans realize~\eqref{eq:exact}.

Assign a distinct seed label to each removal, including repetitions
of a plan. Draw each label with its removed weight. If $B_n$ is its
level, its information is $n+B_n$. Since
$\PP(B_n>b)=R_{n,b}$, the entropy of this seed gives
\begin{equation}\label{eq:upper}
 c_n\le \E B_n=\sum_{b=0}^{n-1}R_{n,b}.
\end{equation}
Merging labels that specify the same plan can only decrease entropy.

\subsection{Uniform counting of output words}
A change of measure makes~\eqref{eq:remainder} tractable. Each test
has $2^n$ leaves. We now average over them with weight $2^{-n}$
while $q_\ell$ still denotes the original channel probability.
Let $u$ be the node after $j$ steps.
A fair request preserves the normalized mass $2^jq_u$. A biased one
multiplies it by $1/2$ or $3/2$, each with probability $1/2$.

Let $U_0=1$, and let $U_k$ be the product of $k$ independent factors
with this equiprobable law. Write $\E_{\rm u}$ for expectation under
this counting measure. The process $(U_k)$ is a nonnegative martingale.
Define $r_b(u)=2^{-b}\{2^bu\}$.

\begin{lemma}\label{lem:stop}
Set $R_{n,b}=0$ for integers $b\ge n$. For every integer $b\ge0$,
\begin{equation}\label{eq:stop}
 R_{n,b}=\max_{\tau\le n}\E_{\rm u}\, r_b(U_\tau),
\end{equation}
where $\tau$ takes values in $\{0,\ldots,n\}$ and is a stopping time
for the filtration $\mathcal G_k$ generated by the first $k$ factors of $U$.
\end{lemma}

\begin{proof}
The sum in~\eqref{eq:remainder} is the uniform average of
$r_b(2^nq_\ell)$. Generate the output of each row from its own
independent stream of fair bits under uniform counting. Fix the first
$n$ bits of the stream assigned to fair requests. Let $\tau$ count
the biased requests. Supply only the first $k$ bits of the other
stream. The test either finishes or asks for another bit from that
stream. The latter occurs exactly when $\tau>k$. Thus $\{\tau>k\}\in\mathcal G_k$ for the fixed fair stream.
The other stream retains its independent fair law and the terminal
normalized mass is $U_\tau$. Averaging over the fixed bits cannot
improve the maximum. Conversely, request the biased row until the
chosen stopping time, then use the fair row. This realizes its payoff.
For integer $b\ge n$, $2^b U_k$ is integral whenever $k\le n$.
\end{proof}

\subsection{Controlling both tails}
Put $R_{\infty,b}=\sup_n R_{n,b}$. By~\eqref{eq:stop} these values are
limits of nondecreasing sequences, each bounded by $2^{-b}$. For integers
$T,B\ge1$ define
\[
 P_{T,B}=\sum_{b=0}^{B-1} R_{T,b},\qquad
 \rho=\frac{\sqrt{1/2}+\sqrt{3/2}}{2}<0.966 .
\]
\begin{proposition}\label{prop:tails}
For the binary channel,
\begin{equation}\label{eq:truncated}
 c_* \le \sum_{b=0}^{\infty} R_{\infty,b}
 \le P_{T,B}+4(0.966)^T+2^{1-B}.
\end{equation}
\end{proposition}

\begin{proof}
By~\eqref{eq:upper}, $\sum_b R_{\infty,b}$ bounds every $c_n$ and
hence their limit. For any bounded stopping time $\tau$, compare
$\tau$ with $\tau\wedge T$. Bounded optional sampling gives
$\E_{\rm u}[U_{\tau\vee T}\mid\mathcal G_T]=U_T$. On the event
$\{\tau>T\}\in\mathcal G_T$ we therefore have
\[
 \E_{\rm u}[r_b(U_\tau)-r_b(U_T)\mid\mathcal G_T]
 \le \min(U_T,2^{-b}),
\]
since $0\le r_b(u)\le\min(u,2^{-b})$. Elsewhere truncation changes
nothing. Taking expectations and then the supremum over bounded
$\tau$ gives
\[
 0\le R_{\infty,b}-R_{T,b}
 \le \E_{\rm u}\min(U_T,2^{-b})
 \le 2^{-b/2}\E_{\rm u}\sqrt{U_T}=2^{-b/2}\rho^T.
\]
Now $\sum_{b\ge0}2^{-b/2}<4$, and the tail starting at $B$ contributes
at most $\sum_{b\ge B}2^{-b}=2^{1-B}$. The estimate $\rho<0.966$ follows
by squaring twice, since $\rho^2=(2+\sqrt3)/4$.
\end{proof}

\subsection{Counting plans of unequal weights}\label{sec:unequal}

The construction in~\eqref{eq:upper} is optimal if every atom must
be a power of two, even allowing all integer levels $b\ge0$.
Indeed, the all-fair test bounds each atom by $2^{-n}$. Splitting
the atoms through level $b$ into units of size $a_b$ gives a feasible
packing. By Lemma~\ref{lem:pack} their total mass is at most
$1-R_{n,b}$. Summing the resulting lower bounds on the level tails
gives equality in the restricted minimum in~\eqref{eq:upper}.
We now allow other numerators in dyadic rational probabilities.

Write $K=2^n$. Suppose $h$ plans of possibly different weights at most
$1/K$ have been removed. For $0<y\le1$ define
\[
 g_y(u)=\frpart{u}\ind_{\{\frpart{u}<y\}}.
\]
If a plan of weight $y/K$ no longer fits, Lemma~\ref{lem:peel}
gives a test with every residual leaf mass strictly below $y/K$.
For zero residual mass any test works. Let $h_\ell$ count the removed
plans meeting this test at leaf $\ell$. Writing
$u=Kq_\ell=m+x$ with $m=\lfloor u\rfloor$ gives
\[
 h_\ell>u-y,\qquad
 h_\ell\ge m+\ind_{\{x\ge y\}}\ge u-g_y(u).
\]
Each removed plan counts once, regardless of its weight. Consequently
\begin{equation}\label{eq:count}
 h/K\ge1-K^{-1}\sum_{\ell\in L_\sigma}g_y(Kq_\ell).
\end{equation}

Under uniform counting, the proof of Lemma~\ref{lem:stop} identifies
the average on the right with an average of stopped rewards
$\E_{\rm u}g_y(U_\tau)$ for $\tau\le n$. Fix a depth $T$ and define
$B_y$ by backward induction. At depth $T$ take $\min(U_T,1)$.
Earlier take the larger of the current reward $g_y(U_k)$ and the
mean of the two next values. The root value $B_y$ bounds the reward
of every bounded stopping time, even when $n>T$. Indeed,
$g_y(u)\le\min(u,1)$ and $\min(U_k,1)$ is a supermartingale by
concavity. On $\{\tau>T\}$ optional sampling bounds the conditional
reward by the terminal value used in the recursion. Thus failure to
fit a plan implies $h/K\ge 1-B_y$.

\begin{proposition}\label{prop:count}
Fix integers $D\ge L\ge1$ and a depth $T$. For $i=D,D-1,\ldots,L$
put
\[
 y_i=i/D,\quad f_i=1-B_{y_i},\quad f_{D+1}=0,\quad
 p_i=y_i(f_i-f_{i+1}),\quad M=1-\sum_{i=L}^D p_i .
\]
Then, interpreting the last term by continuity at $M=0$,
\begin{equation}\label{eq:unequal}
 c_*\le\sum_{i=L}^D p_i\log(1/y_i)+M\log(e/M).
\end{equation}
\end{proposition}

\begin{proof}
The rewards are nonincreasing as $i$ decreases. The terminal value
lies in $[0,1]$, so $0\le f_{i+1}\le f_i\le1$.
At stage $i$ remove plans of weight $y_i/K$ until the cumulative
number of removals is $\lfloor K f_i\rfloor$. Stopping earlier for
lack of capacity would contradict~\eqref{eq:count} and the bound
$B_{y_i}$. At each removal the plan in Lemma~\ref{lem:peel} can be
used with the prescribed weight. Its subtraction preserves
the residual rules. The mass removed at this stage is
\[
 p_{n,i}=\frac{y_i}{K}
 \big(\lfloor K f_i\rfloor-\lfloor K f_{i+1}\rfloor\big).
\]
Complete the residual table of mass $M_n'=1-\sum_i p_{n,i}$
by maximum-weight removals. Each weight $v$ is at most $1/K$ by
the all-fair test. For $0<t\le1$, the total mass of greedy removals
of weight at most $t/K$ is at most $\min(M_n',t)$. Just before the
first such removal the bounding test has $K$ leaves, each of mass
at most $t/K$, as in Lemma~\ref{lem:tail}.

Give each removal its own seed label. Its contribution to excess
entropy is $v\log(1/(Kv))$. Hence the greedy part contributes at most
\[
 \int_0^\infty\min(M_n',2^{-s})\,ds=M_n'\log(e/M_n').
\]
The scheduled part contributes $\sum_i p_{n,i}\log(1/y_i)$.
Since the number of stages is fixed, $p_{n,i}\to p_i$ and $M_n'\to M$.
Passing to the limit proves~\eqref{eq:unequal}.
\end{proof}

\subsection{Using all possible sums of earlier weights}\label{sec:sums}

Consider a test that blocks the next proposed weight. The sum
already removed at a leaf belongs to the additive semigroup
generated by earlier weights. This constraint sharpens the bound on
the remaining mass.

Fix an integer $D>0$ and integers $D\ge i_1>\cdots>i_s>0$.
Set $y_j=i_j/D$ and, as before, $K=2^n$. At stage $j$ remove plans
of weight $y_j/K$ until no more fit. Use a plan attaining the
current capacity and subtract only the prescribed amount. There are
finitely many removals because this amount is positive. Define
\[
 \mathcal L_j=\left\{\sum_{a=1}^j i_a n_a:
                 n_a\in\mathbb Z_{\ge0}\right\},\qquad
 e_j(p)=\max\{r\in\{0,\ldots,i_j-1\}: p-r\in\mathcal L_j\}.
\]
For integer $p\ge0$ this set contains $p\bmod i_j$, since $i_j$
is a generator. Use the following stopping reward:
\begin{equation}\label{eq:reward-sums}
 R_j(u)=\frac{e_j(\lfloor Du\rfloor)+\frpart{Du}}{D}.
\end{equation}
For example, with $D=4$, generators $4,3$ and $u=3/2$, the scaled
leaf starts at $Du=6$. Removing a total of $4$ leaves $2$, while
removing $6$ leaves zero. The reward is $2/4$. A remainder of $1$
would require the unrepresentable sum $5$.

Let $B_j$ be the value at $U_0=1$ of the uniform stopping recursion
of Appendix~\ref{sec:unequal} with reward $R_j$ and terminal bound
$\min(U_T,y_j)$ at a fixed depth $T$. Put $B_0=1$.

\begin{proposition}\label{prop:sums}
The residual mass after stage $j$ is at most $B_j\le y_j$, and
\begin{equation}\label{eq:sum-bound}
 c_*\le \sum_{j=1}^s(B_{j-1}-B_j)\log(1/y_j)+B_s\log(e/B_s).
\end{equation}
\end{proposition}

\begin{proof}
When stage $j$ ends, one test has every residual leaf mass strictly
below $y_j/K$. At any of its leaves put $u=Kq_\ell$ and
$p=\lfloor Du\rfloor$. The total removed at that leaf, in units of
$1/(DK)$, is an integer $z\in\mathcal L_j$. The residual condition
reads $0\le Du-z<i_j$. Hence $0\le p-z<i_j$ and the normalized
residual mass is at most $R_j(u)$. Averaging over the $K$ leaves
bounds the remaining root mass by $B_j$. This uses
$R_j(u)\le\min(u,y_j)$ and the supermartingale argument of
Appendix~\ref{sec:unequal}, so it applies even for $n>T$.

Let $m_0=1$ and let $m_j$ be the actual residual masses. Complete
the last residual by maximum-weight removals. By the greedy tail
estimate in Proposition~\ref{prop:count}, the right side of
\eqref{eq:sum-bound} with $m_j$ in place of $B_j$ bounds the
excess at horizon $n$. Each intermediate $m_j$ has coefficient
$\log(y_j/y_{j+1})>0$. The final variable occurs through
$m_s\log(e y_s/m_s)$, which is nondecreasing on $[0,y_s]$ with
value zero at zero. Thus all substitutions $m_j\le B_j$ are valid.
Taking the limit proves the claim.
\end{proof}

\subsection{Keeping track of earlier multiplicities}\label{sec:prices}

All the removals of one weight form the same collection of plans
regardless of the test. A leaf can use a given numerator many times,
but the total number of such uses across the test is fixed. This
couples the choices made at different leaves in~\eqref{eq:reward-sums}.

Use the stages of Appendix~\ref{sec:sums} and let $m_j$ be the
actual remaining mass after stage $j$. For a stage $j$ choose $k<j$
and a nonnegative integer $l$. Let $M$ be a positive integer. For $p\ge0$ an integer
define
\begin{equation}\label{eq:priced}
 A(p)=
 \begin{cases}
 Mp,&p<i_j,\\
 \displaystyle\max_{a\le j,\ i_a\le p}
  \left(A(p-i_a)-l i_a\ind_{\{a=k\}}\right),&p\ge i_j .
 \end{cases}
\end{equation}
Use the stopping recursion defining $B_j$ with the same terminal
bound and with the new reward
\[
 R_{j,k,l}(u)=\frac{A(\lfloor Du\rfloor)+M\frpart{Du}}{MD}.
\]
Write $B_{j,k,l}$ for the resulting root value.

\begin{proposition}\label{prop:prices}
For every horizon and any such price,
\begin{equation}\label{eq:priced-bound}
 m_j\le B_{j,k,l}+(l/M)(m_{k-1}-m_k).
\end{equation}
\end{proposition}

\begin{proof}
For the bounding test of stage $j$, write $n_a$ for the count of
stage $a$ plans at a given leaf. With $u=Kq_\ell$ and
$p=\lfloor Du\rfloor$, the integer $r=p-\sum_{a\le j} i_a n_a$
satisfies $0\le r<i_j$. Removing the summands one at a time shows
that $A(p)$ is the maximum of $Mr-l i_k n_k$ over these admissible
representations. Indeed no further summand fits once $p<i_j$.
Thus the new reward bounds the normalized residual less a charge of
$l i_k n_k/(MD)$. Its upper bound is still $\min(u,y_j)$, so the
terminal argument is unchanged. Every stage $k$ plan meets the
test exactly once. The average charge over all $K$ leaves is
therefore $(l/M)(m_{k-1}-m_k)$. This proves~\eqref{eq:priced-bound}.
\end{proof}

At priced stages evaluate $A$ until $D$ consecutive entries agree
with the entries $i_j$ positions earlier. The agreement then
continues by~\eqref{eq:priced}, since every shift is at most $D$.
Such a run exists since $A(p+i_j)\ge A(p)$ and $A$ is integer and
bounded by $M(i_j-1)$. The bound follows by induction in
\eqref{eq:priced}, and the uncharged generator $i_j$ gives the
monotonicity along each residue class.

\subsection{Simultaneous charges}\label{sec:many-prices}

At stage $j$ assign a charge $l_{ja}i_a$ for each use of the
generator $i_a$, with integers $l_{ja}\ge0$ and $l_{ja}=0$ for
$a\ge j$. Replace the single charge in~\eqref{eq:priced} by this
charge in the branch for $a$. We will also restrict the generators
available on each path. For the corresponding stopping bound
$B'_j$ we obtain
\begin{equation}\label{eq:all-charges}
 m_j\le B'_j+\sum_{k<j}\frac{l_{jk}}M(m_{k-1}-m_k).
\end{equation}
Indeed the same test sees the counts of all earlier weights.
Summing the charges at each leaf and then averaging proves
\eqref{eq:all-charges} by the proof of Proposition~\ref{prop:prices}.
The last generator is still free. For the numerical certificate we
use the nonzero triples $(j,k,l_{jk})$ below.

\[
\begin{gathered}
 (4,2,1),(4,3,26),(5,3,22),(5,4,98),(6,4,6),(6,5,6),\\
 (7,6,42),(8,7,96),(9,7,4),(10,9,58),(11,9,30),\\
 (12,10,2),(12,11,58),(13,10,4),(13,12,6),(14,11,18),(14,13,26),\\
 (16,15,58),(17,15,24),(18,17,94),(20,16,2),(20,17,1),\\
 (20,18,1),(20,19,14),(21,17,46),(21,19,40),(21,20,120),\\
 (22,17,12),(22,19,4),(22,20,2),(22,21,6).
\end{gathered}
\]

\subsection{Restricting weights by the running minimum}\label{sec:caps}

There is a second use for a running minimum, this time under
uniform counting. Every plan meeting a leaf with normalized
mass $u$ has normalized weight at most the \emph{smallest}
normalized mass along its path. Indeed, at any prefix replace
all subsequent requests by fair ones. The plan still reaches
that prefix, and its resulting complete leaf has normalized
mass equal to the prefix value. The original channel probability
of that complete leaf must contain the plan's weight.

Use the charges of Appendix~\ref{sec:many-prices}. At stage $j$ let
$h$ count the indices $a\le j$ with $i_a$ strictly above $D$
times the path minimum. For $h<j$ use
\[
 A_h(p)=\begin{cases}
 Mp,&p<i_j,\\
 \displaystyle\max_{h<a\le j,\ i_a\le p}
       \{A_h(p-i_a)-l_{ja}i_a\},&p\ge i_j .
 \end{cases}
\]
The charged residual at the blocking leaf is at most
$(A_h(\lfloor Du\rfloor)+M\frpart{Du})/(MD)$. This is the
argument of Proposition~\ref{prop:prices} with every forbidden
generator removed. The period test of Appendix~\ref{sec:prices}
still applies because $i_j$ remains available without charge.

In the stopping recursion start with $h=0$ and update it on
arrival at $u$ to
\[
 \max\big\{h,\#\{a\le j:i_a>\lfloor Du\rfloor\}\big\}.
\]
If it reaches $j$ for the first time, then $u<y_j$. Use the
value $u$ and stop. This bounds every possible continuation by
the martingale property and bounds immediate stopping by the
full mass. Otherwise maximize the charged reward and the mean
of the two child bounds carrying the updated $h$. At depth
$T$ use $\min(U_T,y_j)$ as before. Fixing the fair stream
in Lemma~\ref{lem:stop} preserves the running minimum since fair
requests leave the normalized mass unchanged. Thus the resulting
root bounds apply to all tests and horizons. Scale the values at
depth $k$ by $MD2^{2T-k}$ for exact integer evaluation.

At each leaf the first $h$ generators are absent from its actual
representation. The restriction thus preserves
\eqref{eq:all-charges}, including at the first time $h=j$, when
the normalized original mass already bounds the residual.

\section{Arithmetic for the binary interval}\label{sec:checks}

This appendix gives the input data and rounding rules for
Theorem~\ref{th:excess}. On the lower side we average over biased
outputs, giving each common move weight three. On the upper side
both moves have weight one under uniform counting. In particular,
the two backward recursions use different continuation weights.

\subsection{Logarithms and the walk}\label{sec:logs}

Use $Q=10^{12}$ for credits and $A=10^{21}$ for logarithms. To
enclose $A\ln x$ for rational $1<x\le2$, put $z=1-1/x$, $p_0=A$,
$p_i=\lfloor zp_{i-1}\rfloor$ and
\[
 l(x)=\sum_{i=1}^{80}\lfloor p_i/i\rfloor,\qquad
 u(x)=l(x)+241.
\]
Since $z\le1/2$, induction gives $0\le Az^i-p_i<2$. The error per
summand is less than three. The tail of the series for $-A\ln(1-z)$
is at most $A/(81\cdot 2^{80})<1$. Hence
$l(x)\le A\ln x\le u(x)$. Set both bounds to zero at one.
For larger arguments first extract powers of two and add the
corresponding multiples of the bounds for $A\ln2$.

In~\eqref{eq:lower} collect terms as
$L_N=(a_N-b_N\log 3)/4^N$. Starting at $a_0=b_0=0$, put
$J_k=\{j:0\le j\le k,\ 3^j<2^k\}$ and compute
\[
 a_k=4a_{k-1}+\sum_{j\in J_k}\binom{k}{j}3^j,\qquad
 b_k=4b_{k-1}+\sum_{j\in J_k}\frac{j}{k}\binom{k}{j}3^j .
\]
The second sum is integral by the adjacent binomial identity.
Substitution of $l(3)/u(2)$ and $u(3)/l(2)$ gives
$1.066692858174<L_{512}<1.066692858175$.

\subsection{Distribution of the minimum}\label{sec:prefix-check}

Fix $N=512$ and the selection deadline $H=180$.

First compute the strict tail $C$ from Appendix~\ref{sec:prefix}.
The minimum of $\widehat U$ is attained at a unique time, since
no nonempty product of the factors equals one. At this time $k$,
every nonempty prefix of the reversed first $k$ factors has product
below one. Every nonempty prefix of the suffix has product above one.
Conversely these two conditions identify the minimum.

Let $d_{k,j}$ count the first type of paths with $j$ common moves,
with weight $3^j$. Start from $d_{0,0}=1$ and use zero outside
$0\le j\le k$. For $k>0$ set
\[
 d_{k,j}=\ind_{\{3^j<2^k\}}(d_{k-1,j}+3d_{k-1,j-1}).
\]
For the second type, let $a_m$ be the total weight at length $m$.
Partitioning by the minimum time gives
$a_0=1$ and $a_m=4^m-\sum_{k=1}^m a_{m-k}\sum_j d_{k,j}$. Thus
\begin{equation}\label{eq:tailmin}
 C(x)=4^{-N}\sum_{k=0}^N\sum_{j=0}^k
 d_{k,j}a_{N-k}\ind_{\{3^j>2^k x\}} .
\end{equation}
For the example in Appendix~\ref{sec:prefix}, this gives
$0.057<C(7/15)+(11/16)C(8/15)-1<0.058$.
A separate forward count discards paths as soon as the product is
at most a given barrier. At barrier $\beta/w$ let $l_i$ denote the
surviving weight at step $i$, starting with $l_0=1$. Then
$h_i(w)=4l_{i-1}-l_i$ in~\eqref{eq:restart}.

\subsection{Lower bounds on the conditional gains}\label{sec:cert-pot}

Use the following states for the first selection after a restart.
For $1\le j\le42$ and $0\le k<j$ set $w=3^j/2^{j+k}$, where
$j$ counts common moves and $k$ rare moves since the last minimum.
Require $1<w<1024$ and $\beta=w-\lfloor w\rfloor\ge1/2$.
With $d=\lfloor w\rfloor$ and $b=w/(d+1)$, check
$w u(b/\beta)\le dA$ to ensure $K_w\le d$.
Here $u(\cdot)$ is the upper logarithm bound in
Appendix~\ref{sec:logs}.

We describe a common lower sum for~\eqref{eq:improved-gain}
and~\eqref{eq:convex-credit}. Denote the current normalized product
by $v$ and the nondecreasing function by $F$, with $F=0$ on
$[0,a]$. For the first gain take $(v,F,a)=(w,f_w,\beta)$.
For a descendant use $(v,F,a)=(u,q,\max(b,u-\lfloor u\rfloor))$
as in Lemma~\ref{lem:nested}. For the alternative single gain use
$v=w$, $a=\beta$ and $F(x)=(\ln(x/\beta))_+$ for $x>0$.
Include $a,1$ and every point $v3^i/2^k\in(a,1)$ with
$0\le i\le k\le112$ in the grid. For the first gain include $b$ as
well. The depth $112$ limits the grid only. All probabilities use
the full $512$-step law.

At each grid point $x$ compute rational enclosures
$[l_x,u_x]$ of $AF(x)$ using the logarithm bounds. At $a$ use
zero exactly. To evaluate $f_w$ above $b$ use the identity
\[
 f_w(x)=\ln(b/\beta)+\frac{w-dx}{dx}\ln\frac b{w-dx}.
\]
For the descendant use $q(x)=\ln(x/a)-f_w(x)+f_w(a)$ for $x>a$,
subtracting opposite endpoints. For adjacent points $x<y$,
monotonicity yields
\[
 A\,\E F(\min(1,vV'))\ge
 \sum_{[x,y]}(l_y-u_x)_+\,\PP(V'\ge y/v)=:S_F .
\]
Indeed each difference is a lower bound for the corresponding
increment whenever that interval has been traversed.
Use the inclusive tail, obtained from~\eqref{eq:tailmin} by replacing
$>$ by $\ge$. Set
\[
 G_F(v)=\left\lfloor
 \frac{Q}{u(2)}[S_F-P_F]_+\right\rfloor,\qquad
 P_F=\begin{cases}
 u(b/\beta),&F=f_w,\\
 (\lfloor v\rfloor/v)u_1,&\text{otherwise}.
 \end{cases}
\]
In the second case we use zero if
$\PP(V'\ge a/v)\le\lfloor v\rfloor/v$, since $F$ vanishes below $a$.
Keep the $163$ states having positive first gain.

For $j\le11$, after selecting $w$ allow one additional gain at
relative depths $1$ through $16$. At depth $l$ with $i$ common moves
put $v=w3^i/2^l$. Set its value to zero at $v\le1$. Otherwise take the
larger of the current descendant gain and the conditional continuation
with probabilities $1/4,3/4$. The current gain at depth zero and the
continuation at depth $16$ are zero. Add the floor of the resulting
expectation to the first gain. For $j>11$ omit this addition.
Compare the sum with the alternative single gain at $w$ and keep
the larger integer $\widetilde G(w)$. This gives, for example,
\[
 \widetilde G(27/16)=16631671913,\qquad
 \widetilde G(729/256)=12914588023.
\]
The depth constraint holds because $H+16\le N$.
The conditional argument in Lemma~\ref{lem:nested} allows the
restart rule to remain unchanged.

\subsection{Combining the lower bounds}

Retain exact expectations in Proposition~\ref{prop:prefix}.
Let $P_a(w)$ be the numerator with $a$ steps left and denominator
$4^a$. At $a=0$ the skip value is zero. Otherwise use
\[
 P_{a-1}(\max(1,w/2))+3P_{a-1}(3w/2).
\]
At an eligible state maximize this against
\[
 4^a\widetilde G(w)+\sum_{i=1}^a h_i(w) P_{a-i}(1).
\]
Conditioning on the next move or the first return gives these two
values directly, by the induction in Proposition~\ref{prop:prefix}.
With $P=P_{180}(1)$ the calculation gives
\begin{align}
 \lfloor P/4^{180}\rfloor &=12913071969,\notag\\
 1.0796059301438 &< L_{512}+\frac{P}{Q4^{180}}
                      <1.0796059301439 .\label{eq:joint}
\end{align}
For the second line use the two logarithm ratios in
Appendix~\ref{sec:logs} and the full numerator $P$.
The right endpoint bounds this witness alone.

\subsection{Upper bound by elimination}\label{sec:cert-sums}

Use $D=512$, $T=144$, $M=1024$ and take the $24$ generators in the order shown below.
\[
\begin{gathered}
 512,384,320,256,192,160,128,96,80,64,56,48,\\
 40,32,28,24,22,20,18,17,16,15,14,13 .
\end{gathered}
\]

Use the charges of Appendix~\ref{sec:many-prices} and the path
restriction of Appendix~\ref{sec:caps}. At depth $k$ after $i$ common
moves write $D3^i=2^kp+r$, $0\le r<2^k$. Update $h$ on arrival.
When $h<j$ and $k<T$, maximize
\[
       (2^k A_h(p)+Mr)4^{T-k}
\]
against the sum of the two child integers. For $h=j$ use
$MD3^i4^{T-k}$. At depth $T$ use $M\min(D3^i,2^Ti_j)$.
Dividing each root integer by $MD4^T$ gives the $B'_j$.

By the proof of Proposition~\ref{prop:sums}, the actual remaining
masses give an upper bound in natural units of
\[
 \sum_{j=1}^{23}m_j\ln(i_j/i_{j+1})
       +m_{24}\bigl(1+\ln(y_{24}/m_{24})\bigr).
\]
Here $i_1=D$ and $m_0=1$. The last term is increasing on
$[0,y_{24}]$ with its continuous value at zero, and stage $24$ has
no charges. Substitute
$m_{24}\le B'_{24}\le y_{24}$. To handle the signs in
\eqref{eq:all-charges}, start with coefficients
$d_j=\ln(i_j/i_{j+1})$. For $j=23,\ldots,1$ add $d_jB'_j$ to the
constant term and, for each charge at stage $j$, update
\[
 d_{k-1}\gets d_{k-1}+d_j l_{jk}/M,\qquad
 d_k\gets d_k-d_j l_{jk}/M .
\]
A nonnegative coefficient at elimination is essential. Initialize
lower and upper bounds for $d_j$ by $(i_j-i_{j+1})/i_j$ and
$(i_j-i_{j+1})/i_{j+1}$. Propagate the upper endpoint of $d_j$
in the increasing update of the upper bound and in the decreasing
update of the lower bound. The least lower endpoint at elimination
is $6199/121856>0$. For the value itself use both endpoints of
the logarithm enclosures of Appendix~\ref{sec:logs}, subtracting
opposite endpoints. Divide the final constant by $\ln2$ to get
the upper estimate $U_{\min}$ in bits. The result is

\begin{equation}\label{eq:cap-upper}
 1.204220943368<U_{\min}<1.204220943369 .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{th:excess}]
Section~\ref{sec:walk} gives monotonicity and convergence. The
conditional estimates above imply
$c_*\ge c_{512}\ge L_{512}+P/(Q4^{180})$. Equation~\eqref{eq:joint}
proves the lower bound. The elimination applies at every horizon,
so $c_*\le U_{\min}$ and~\eqref{eq:cap-upper} gives the upper bound.
\end{proof}

\clearpage
\subsection{Finite realizations}\label{sec:finite-witness}
For a small check of~\eqref{eq:cap}, choose output $0$ in a tie.
The program \texttt{checks/verify.py} enumerates the resulting plans.
For each plan it checks agreement on common prefixes and replays every
input word. For each of the $1{,}364$ pairs $(x^n,y^n)$ the program
computes the target separately from the construction. In units of
$4^{-n}$ the required mass is
\[
 2^{\#\{i:x_i=1\}}3^{\#\{i:x_i=0,\,y_i=1\}} .
\]
This comparison preserves the input labels even when a permutation
of the rows leaves the seed entropy unchanged.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Horizon $n$ & 1 & 2 & 3 & 4 & 5\\
\midrule
Plans removed & 3 & 8 & 20 & 46 & 107\\
Equalities in \eqref{eq:exact} checked & 4 & 16 & 64 & 256 & 1,024\\
\bottomrule
\end{tabular}
\end{center}
At $n=2$ the greedy probabilities are $(4,4,2,2,1,1,1,1)/16$,
of entropy $11/4$ bits. The exact optimum reported in
\cite[Theorem~8 and Proposition~9]{Maniches} is $13/4-(3/8)\log 3=2.655639\ldots$ bits.
The greedy construction therefore incurs a strict penalty at two uses
even though it attains the optimal asymptotic rate.

The program \texttt{checks/certificate.py} reads the generators,
charges and two-use response strings from the source. For the lower
estimate it counts positive suffixes directly. For the upper estimate
it minimizes the difference between the original mass and the
charged reward, using an independent shortest-path computation of
the least debit in each residue class.


\begin{thebibliography}{10}
\raggedright

\bibitem{Compton}
S. Compton, D. Katz, B. Qi, K. Greenewald, and M. Kocaoglu,
\href{https://proceedings.mlr.press/v206/compton23a.html}{\emph{Minimum-entropy
coupling approximation guarantees beyond the majorization barrier}},
Proc. Mach. Learn. Res. \textbf{206} (2023), 10445--10469.

\bibitem{ComptonPTAS}
S. Compton,
\href{https://ieeexplore.ieee.org/abstract/document/11597995}{\emph{Efficient
$\varepsilon$-approximate minimum-entropy couplings}},
IEEE Trans. Inf. Theory \textbf{72} (2026), no.~9, 6343--6357.
See also \href{https://arxiv.org/abs/2509.19598v3}{arXiv:2509.19598v3}.

\bibitem{KM}
D. Koller and N. Megiddo,
\href{https://theory.stanford.edu/~megiddo/pdf/smallsupport.pdf}{\emph{Finding
mixed strategies with small supports in extensive form games}},
Int. J. Game Theory \textbf{25} (1996), 73--92.

\bibitem{LiCoupling}
C. T. Li,
\href{https://doi.org/10.1109/TIT.2021.3076986}{\emph{Efficient approximate minimum entropy
coupling of multiple probability distributions}},
IEEE Trans. Inf. Theory \textbf{67} (2021), no.~8, 5259--5268.

\bibitem{LiBook}
C. T. Li,
\href{https://doi.org/10.1561/0100000141}{\emph{Channel simulation:
theory and applications to lossy compression and differential privacy}},
Found. Trends Commun. Inf. Theory \textbf{21} (2024), no.~6, 847--1106.

\bibitem{Maniches}
S. Maniches, \emph{The seed entropy of exact causal channel realizations:
an exact two-use value and a three-use construction},
\href{https://arxiv.org/abs/2612.27484v1}{arXiv:2612.27484v1}, 2026.

\bibitem{SY}
Y. Y. Shkel and A. K. Yadav, \emph{Information spectrum converse for
minimum entropy couplings and functional representations},
\href{https://arxiv.org/abs/2305.05745}{arXiv:2305.05745}, 2023.

\bibitem{Spitzer}
F. Spitzer,
\href{https://doi.org/10.1090/S0002-9947-1956-0079851-X}{\emph{A combinatorial
lemma and its application to probability theory}},
Trans. Amer. Math. Soc. \textbf{82} (1956), 323--339.

\bibitem{SV}
Y. Steinberg and S. Verd\'u,
\href{https://doi.org/10.1109/18.335877}{\emph{Channel simulation and
coding with side information}},
IEEE Trans. Inf. Theory \textbf{40} (1994), no.~3, 634--646.

\bibitem{YuTan}
L. Yu and V. Y. F. Tan,
\href{https://doi.org/10.1109/TIT.2018.2857763}{\emph{Asymptotic coupling
and its applications in information theory}},
IEEE Trans. Inf. Theory \textbf{65} (2019), no.~3, 1321--1344.
See also \href{https://arxiv.org/abs/1712.06804v3}{arXiv:1712.06804v3}.

\end{thebibliography}
\end{document}